\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[titles]{tocloft}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{graphicx}
\usepackage{xcolor}
\definecolor{citewarm}{HTML}{B5403B}
\definecolor{refcool}{HTML}{2C5AA0}
\definecolor{easy}{HTML}{1B9E77}
\definecolor{open}{HTML}{9A9A9A}
\definecolor{hard}{HTML}{D95F02}
\usepackage{tikz}
\usetikzlibrary{positioning,decorations.pathreplacing,calc}
\usepackage[colorlinks=true,linkcolor=refcool,citecolor=citewarm,urlcolor=refcool]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{environ}

\setlist{itemsep=1pt,parsep=0pt,topsep=3pt,partopsep=0pt}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Imported Theorem}
\newtheorem{headline}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{fact}{Imported Theorem}{Imported Theorems}

\makeatletter
\theoremstyle{plain}
\newcommand{\rst@thename}{}
\newtheorem*{rst@plain}{\rst@thename}
\def\rst@name@theorem{Theorem}
\def\rst@name@lemma{Lemma}
\def\rst@name@corollary{Corollary}
\def\rst@name@proposition{Proposition}
\NewEnviron{restatable}[3][]{%
  \def\rst@tmptitle{#1}%
  \ifx\rst@tmptitle\@empty\begin{#2}\BODY\end{#2}\else\begin{#2}[#1]\BODY\end{#2}\fi
  \expandafter\xdef\csname rst@num@#3\endcsname{\csname the#2\endcsname}%
  \expandafter\global\expandafter\let\csname rst@body@#3\endcsname\BODY
  \expandafter\gdef\csname rst@title@#3\endcsname{#1}%
  \expandafter\xdef\csname rst@env@#3\endcsname{#2}%
  \expandafter\gdef\csname #3\endcsname{\@ifstar{\rst@do{#3}}{\rst@do{#3}}}}
\newcommand{\rst@do}[1]{%
  \begingroup
  \edef\rst@tmpenv{\csname rst@env@#1\endcsname}%
  \edef\rst@thename{\csname rst@name@\rst@tmpenv\endcsname\space\csname rst@num@#1\endcsname}%
  \renewcommand{\label}[2][]{}%
  \expandafter\let\expandafter\rst@b\csname rst@body@#1\endcsname
  \expandafter\let\expandafter\rst@t\csname rst@title@#1\endcsname
  \ifx\rst@t\@empty\begin{rst@plain}\rst@b\end{rst@plain}%
  \else\begin{rst@plain}[\rst@t]\rst@b\end{rst@plain}\fi
  \endgroup}
\makeatother
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{problem}{Open Problem}{Open Problems}
\crefname{claim}{Claim}{Claims}
\crefname{headline}{Theorem}{Theorems}

\newcommand{\pflab}[2]{\ensuremath{\langle#1\rangle}#2}
\newenvironment{steps}{\begin{list}{}{%
    \setlength{\leftmargin}{2.1em}\setlength{\labelwidth}{1.9em}\setlength{\labelsep}{0.2em}%
    \setlength{\itemsep}{2pt}\setlength{\parsep}{1pt}\setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}%
    }}{\end{list}}
\newcommand{\step}[2]{\item[\pflab{#1}{#2}.]}
\newcommand{\qedstep}[2]{\item[\pflab{#1}{#2}.]\textsc{q.e.d.}}
\newcommand{\pf}{\par\textsc{Proof:}\ }
\newcommand{\sref}[2]{\pflab{#1}{#2}}
\newcommand{\Assume}{\textsc{Assume:}\ }

\newcommand{\Let}{\textsc{Let:}\ }

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\polylog}{\mathrm{polylog}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\VS}{\mathrm{VS}}

\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\LD}{\mathsf{LD}}
\newcommand{\BP}{\mathsf{BP}}
\newcommand{\RL}{\mathsf{RL}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Bayes}{\mathsf{B}}
\newcommand{\Gibbs}{\mathsf{G}}
\newcommand{\Alp}{\mathsf{A}_{\mathrm{LP}}}
\newcommand{\Alin}{\mathsf{A}_{\mathrm{lin}}}
\newcommand{\Aone}{\mathsf{A}_{\ell_1}}
\newcommand{\Hb}{\mathrm{h}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\Bern}{\mathrm{Bern}}
\newcommand{\lenETH}[1]{\mathrm{ETH}^{\mathrm{len}}_{#1}}
\newcommand{\LPRG}{\mathrm{LPRG}}
\newcommand{\lenLPRG}[1]{\mathrm{LPRG}^{\mathrm{len}}_{#1}}
\newcommand{\mVC}{m_{\mathrm{VC}}}
\newcommand{\mUC}{m_{\mathrm{UC}}}

\title{The Price of Bayes-Optimal In-Context Learning}
\hypersetup{pdftitle={The Price of Bayes-Optimal In-Context Learning},
  pdfauthor={Xiaoyu Li}}
\author{Xiaoyu Li\thanks{University of New South Wales, \texttt{xiaoyulics@gmail.com}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In-context learning is often explained as implicit Bayesian inference: given labeled examples of a task
drawn from a prior, the learner predicts like the posterior. We determine the computational price of
this explanation for task families whose labels depend on few bits of the task description, such as
quantized models on sparse data, and we compare it with the price of merely learning. The comparison
uses the recent refutations of the Exponential Time Hypothesis by OpenAI and Anthropic.
\begin{itemize}[leftmargin=1.2em]
\item \textbf{Bayesian inference in context is counting.} For $\kappa$-local task families with $N$-bit
descriptions under the uniform prior, the posterior predictive and posterior sampling reduce to
$\#\kappa$-SAT. Without label noise they run in time $\poly(m)\cdot2^{o(N)}$ on contexts of every length $m$
when $\kappa=o((\log N)^{1/4}/\sqrt{\log\log N})$, and label noise is handled by error profiles. A two-variable
gadget gives contexts that are always consistent and whose posterior predictive is $2\#F/(2\#F+1)$ for a
CNF $F$. So approximating the posterior predictive within $1/4$ needs time $2^{(1-\gamma)N}$ at locality
$O(\log N)$ under CNF-SETH, and time $2^{N/\polylog N}$ at locality $3$ under a length form of ETH. At
constant locality, Bayesian inference in context is SAT parameterized by formula length.
\item \textbf{Learning in context is cheap.} The Bayes risk of any class with $N$-bit descriptions is at
most $N/(m+1)$ after $m$ examples. For binarized perceptrons and literal disjunctions on sparse data, the
very families of the lower bounds, a linear program is a polynomial-time in-context learner with
essentially the same sample efficiency. Every $\kappa$-local family is linear over $\sum_{j\le\kappa}\binom
Nj$ local Fourier features, so regression in context learns it from $N^{O(\kappa)}$ examples, in time
polynomial in $N^\kappa$ and the inverse accuracy.
\item \textbf{The average case.} For Goldreich's random local functions, the Bayes risk is at most
$N/(m+1)$, while every in-context learner yields a distinguisher for Goldreich's generator, with the same
running time up to a linear term, whose advantage is $1/2$ minus the risk. Under a local pseudorandom
generator hypothesis with polynomial stretch, polynomial-time in-context learners need polynomially more
examples than the Bayes predictor. Under its length form at linear stretch, which the new algorithms refute
below rate $1/2$, the Bayes predictor of the refutations is optimal up to polylogarithmic factors in the
exponent.
\end{itemize}
For transformers, these bounds limit the length of a chain of thought that computes the posterior
predictive, and they separate Bayes-optimal in-context learning from the regression-type in-context
learning that transformers are known to implement.
\end{abstract}

\newpage
\setcounter{tocdepth}{2}
{\small\tableofcontents}
\newpage

\section{Introduction}\label{sec:intro}

A transformer that learns in context receives labeled examples of a task and predicts the label of a
query, with no update of its weights. A widely used explanation of this ability is Bayesian: pretraining
on a distribution of tasks teaches the model to predict like the posterior of that distribution, given
the examples in its context~\cite{XRLM22,PAG24}. Prior-fitted networks are trained for exactly this
purpose~\cite{MHPGH22}. Other work shows that transformers can implement learning algorithms in context,
such as least squares, ridge regression and gradient descent~\cite{GTLV22,ASA+23,vONR+23,BCW+23}, and
experiments find that models trained on diverse task families leave the Bayes estimator of their
pretraining prior and follow such algorithms instead~\cite{RPCG23}.

This paper asks what Bayes-optimality in context costs, and how the cost compares with that of learning
in context at all. We answer the question in exact exponents for a natural class of discrete task
families. In these families there are $2^N$ tasks, and the posterior is a sum over all of them. The
answer turns on the recent refutations of the Exponential Time Hypothesis (ETH) by OpenAI and
Anthropic~\cite{OAI26,Cla26}. Both count the satisfying assignments of a $k$-CNF on $n$ variables in
time $2^{n/(\log n)^{1/2-o(1)}}$. The companion paper~\cite{Li26} determined what these algorithms mean for
proper learning. Here they supply the upper bounds for Bayesian prediction, and the hypotheses that
survive them, CNF-SETH and a length form of ETH, supply the lower bounds.

\subsection{The model}\label{sec:intro-model}

A class $\cH=\{h_w:w\in\{0,1\}^N\}$ is \emph{$\kappa$-local} if for each input $x$ the label $h_w(x)$
depends only on at most $\kappa$ bits of $w$~\cite{Li26}. Quantized models on sparse data are local. A
binarized perceptron $x\mapsto\ind[\langle\sigma,x\rangle\ge0]$ with $\sigma\in\{\pm1\}^N$ is $k$-local on
$k$-sparse inputs, and so are literal disjunctions, quantized embedding models on bags of $k$ tokens, and
Goldreich's random local functions~\cite{Gol00}.

An \emph{episode} draws a task $w$ uniformly from $\{0,1\}^N$, inputs $x_1,\dots,x_{m+1}$ independently
from a distribution $\cD$, and labels $y_i=h_w(x_i)$, each flipped independently with probability
$\eta<1/2$. An \emph{in-context learner} sees the context $S=((x_1,y_1),\dots,(x_m,y_m))$ and the query
$x_{m+1}$ and predicts $y_{m+1}$; its \emph{risk} is its error probability. The \emph{Bayes in-context
predictor} predicts $1$ when the posterior predictive $p_S(x_{m+1})=\Pr[h_w(x_{m+1})=1\mid S]$ is at least
$1/2$. It has the least risk of all in-context learners. We call the computation of $p_S(x)$ for given
$S$ and $x$ \emph{Bayesian inference in context}.

\subsection{Results}\label{sec:intro-results}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  reg/.style={font=\footnotesize,align=center,text width=#1},
  tk/.style={font=\footnotesize,anchor=north},
  ttl/.style={font=\small\bfseries,anchor=south west,inner sep=0pt}]
% ---------- row 1: worst case, locality ----------
\node[ttl] at (0,7.45) {Bayesian inference in context, worst case, by locality $\kappa$};
\fill[easy!30] (0,6.4) rectangle (4.6,7.2);
\fill[open!25] (4.6,6.4) rectangle (9.6,7.2);
\fill[hard!30] (9.6,6.4) rectangle (15.2,7.2);
\draw[thin,black!50] (0,6.4) rectangle (15.2,7.2);
\node[reg=4.4cm] at (2.3,6.8) {$2^{o(N)}$, unconditional};
\node[reg=4.8cm] at (7.1,6.8) {equivalent to $\#k$-SAT\\ with $k=(\log N)^{\Theta(1)}$};
\node[reg=5.4cm] at (12.4,6.8) {$2^{(1-\gamma)N}$ under CNF-SETH};
\node[tk,anchor=north west] at (0,6.35) {$1$};
\node[tk] at (4.6,6.35) {$(\log N)^{1/4-o(1)}$};
\node[tk] at (9.6,6.35) {$K\log N$};
\draw[easy,very thick,decorate,decoration={brace,amplitude=4pt,mirror}] (0,5.75) -- (2.4,5.75);
\node[font=\footnotesize,align=left,anchor=north west] at (0,5.5) {constant $\kappa\ge3$: exponent\\ $N/\polylog N$ under $\lenETH{C}$};
\node[font=\footnotesize,align=left,anchor=north west] at (5.0,5.75) {PAC in-context learning of the same families (binarized\\ perceptrons, literal disjunctions): polynomial time for every\\ $\kappa$ (\cref{thm:lp}).};
% ---------- row 2: average case, context length ----------
\node[ttl] at (0,3.85) {Random local functions of arity $k$, average case, by context length $m$};
\fill[hard!30] (0,2.8) rectangle (5.6,3.6);
\fill[open!25] (5.6,2.8) rectangle (10.0,3.6);
\fill[easy!30] (10.0,2.8) rectangle (15.2,3.6);
\draw[thin,black!50] (0,2.8) rectangle (15.2,3.6);
\node[reg=5.4cm] at (2.8,3.2) {no polynomial-time learner reaches\\ risk below $1/6$ under $\LPRG_s$};
\node[reg=4.2cm] at (7.8,3.2) {open};
\node[reg=5.0cm] at (12.6,3.2) {polynomial time\\ by regression in context};
\node[tk,anchor=north west] at (0,2.75) {$m=\Theta(N)$};
\node[tk] at (5.6,2.75) {$N^{s}$};
\node[tk] at (10.0,2.75) {$O(N^{k})$};
\draw[hard,very thick,decorate,decoration={brace,amplitude=4pt,mirror}] (0,2.15) -- (2.6,2.15);
\node[font=\footnotesize,align=left,anchor=north west] at (0,1.9) {time $2^{N/\polylog N}$: Bayes predictor,\\ matching under $\lenLPRG{c}$};
\node[font=\footnotesize,align=left,anchor=north west] at (5.0,2.15) {Bayes risk at most $N/(m+1)$ at every context length\\ (\cref{thm:risk}).};
% ---------- legend ----------
\fill[easy!30] (0.0,0.35) rectangle (0.35,0.65); \node[anchor=west,font=\footnotesize] at (0.4,0.5) {polynomial or subexponential, unconditional};
\fill[open!25] (7.0,0.35) rectangle (7.35,0.65); \node[anchor=west,font=\footnotesize] at (7.4,0.5) {open};
\fill[hard!30] (8.6,0.35) rectangle (8.95,0.65); \node[anchor=west,font=\footnotesize] at (9.0,0.5) {hard under a stated hypothesis};
\end{tikzpicture}
\caption{The price of Bayes-optimality. Row~1: exact or approximate (within $1/4$) Bayesian inference in
context for $\kappa$-local families (\cref{thm:bayesalg,thm:hardness}); the middle window is the locality
window of~\cite{Li26}. Row~2: in-context learning of Goldreich's random local functions
(\cref{thm:regimes,cor:regimes}). The regimes are not drawn to scale.}
\label{fig:regimes}
\end{figure}

Three theorems make the comparison. \Cref{fig:regimes} summarizes them.

\begin{headline}[Bayesian inference in context is counting; \cref{thm:bayesalg,thm:hardness}]\label{thm:A}
Let $\cH$ be $\kappa$-local with $N$-bit descriptions, under the uniform prior.
\begin{enumerate}[label=(\arabic*)]
\item Without label noise, the posterior predictive and exact posterior samples can be computed in time
$\poly(N,m)\cdot2^{O(\kappa^2N\log\log N/\sqrt{\log N})}$ for contexts of every length $m$. With a rational
noise rate $a/b$ they take time $\poly(N,m,\log b)\cdot2^{O(\kappa m/\sqrt{\log m})}$ for $m\ge\max\{\kappa,2\}$.
Exact Bayesian inference in context is equivalent to $\#\kappa$-SAT, up to a factor $2$ in the locality.
\item Under CNF-SETH, for every $\gamma>0$ there is $K$ such that no algorithm approximates the posterior
predictive within $1/4$ in time $O(2^{(1-\gamma)N})$ for binarized perceptrons, or for literal
disjunctions, on $(K\log N)$-sparse data. The hard contexts have polynomial size and are consistent.
\item Under the length form $\lenETH{C}$ of ETH, for literal disjunctions on $3$-sparse data no algorithm
does so in time $2^{N/(\log N)^{C+\theta}}$ on contexts of $O(N^2)$ examples, for every $\theta>0$. At constant
locality, Bayesian inference in context is SAT parameterized by formula length, up to polylogarithmic
factors in the exponent.
\end{enumerate}
\end{headline}

Part~(1) is the version-space and error-profile machinery of~\cite{Li26} applied to prediction. The
lower bounds come from one gadget. For a CNF $F$, add a variable $a$ to every clause as $\neg a$, and add
clauses that set every other variable to $0$ when $a$ is false; add one free variable for $a$ true. The
satisfying assignments are $2\#F$ assignments with $a=1$ and one with $a=0$. As a context, this formula is
consistent for every $F$, and the posterior probability that $a=1$ is $2\#F/(2\#F+1)$, which is $0$ or at
least $2/3$ according to whether $F$ is satisfiable. So the difficulty is not consistency, which is
trivial here, but the posterior.

\begin{headline}[Learning in context is cheap; \cref{thm:risk,thm:lp,thm:linear,thm:regression}]\label{thm:B}
\begin{enumerate}[label=(\arabic*)]
\item For every class with $N$-bit descriptions and every input distribution, the Bayes risk after $m$
examples is at most $N/(m+1)$, and at most $\eta+(1-2\eta)N/((1-\Hb(\eta))(m+1))$ with label noise $\eta$,
where $\Hb$ is the binary entropy.
\item For binarized perceptrons and literal disjunctions on $k$-sparse data, for every $k$, a linear
program is a polynomial-time in-context learner with error at most $\eps$, with probability at least
$1-\delta$, from $O((N\log(1/\eps)+\log(1/\delta))/\eps)$ examples, for every input distribution and every
task.
\item Every $\kappa$-local class is linear over $D_\kappa=\sum_{j\le\kappa}\binom Nj$ local Fourier features.
Regression in context learns it, also agnostically, to error $\eps$ with probability $1-\delta$, in time
$\poly(N,D_\kappa,1/\eps,\log(1/\delta))$ from $O((D_\kappa+\log(1/\delta))/\eps^2)$ examples.
\end{enumerate}
\end{headline}

Parts (2) and \cref{thm:A}(2) concern the same families on the same contexts. At locality $K\log N$, the
Bayes predictor needs time $2^{(1-\gamma)N}$ under CNF-SETH, while a linear program learns the family in
polynomial time with the sample efficiency of the Bayes predictor up to a logarithmic factor. The expensive
part of Bayes-optimal in-context learning is the Bayes-optimality, not the learning.

The hard contexts of \cref{thm:A} are atypical for the prior: every label in them is positive. The third
theorem works in the average case, over the task distribution itself. Goldreich's function with predicate
$P\colon\{0,1\}^k\to\{0,1\}$ maps $w$ and random $k$-tuples $\tau_1,\dots,\tau_m$ of indices to the bits
$P(w_{\tau_j})$~\cite{Gol00,App16}. As a task family, its tasks are $w\in\{0,1\}^N$ and its inputs are
$k$-tuples.

\begin{headline}[Random local functions; \cref{thm:regimes,cor:regimes}]\label{thm:C}
For the random local functions of a predicate of arity $k$, under the uniform distribution on
$k$-tuples:
\begin{enumerate}[label=(\arabic*)]
\item the Bayes risk is at most $N/(m+1)$, and the Bayes predictor runs in time
$\poly(m)\cdot2^{O(N\log\log N/\sqrt{\log N})}$;
\item regression in context has risk at most $\eps$ from $O(N^k\log(1/\eps)/\eps)$ examples, in polynomial
time;
\item every in-context learner $A$ yields a distinguisher for Goldreich's generator with $m+1$ outputs that
runs in the time of $A$ plus $O(mk\log N)$ and has advantage exactly $|1/2-R_m(A)|$.
\end{enumerate}
So under a local pseudorandom generator hypothesis $\LPRG_s$ with stretch $N^s$, no polynomial-time
in-context learner has risk below $1/6$, for large $N$, at a context length $m(N)\le\lceil N^s\rceil-1$ computable
in polynomial time, although at $m=\lceil N^s\rceil-1$ the Bayes risk is at most $N^{1-s}$. Under its length form
$\lenLPRG{c}$ at linear stretch, an in-context learner needs time more than $2^{N/(\log N)^c-1}$ to reach risk
below $1/6$ from $\lceil\alpha N\rceil-1$ examples, for a large enough constant $\alpha$, and the Bayes predictor of~(1) reaches
risk $1/\alpha$ in time $2^{N/(\log N)^{1/2-o(1)}}$. The hypothesis $\lenLPRG{c}$ is false for $c<1/2$, by the new
algorithms, and open for $c\ge1/2$.
\end{headline}

\paragraph{Consequences for transformers.}
A polynomial-size transformer whose weights are computed in polynomial time, for example by a
polynomial-time training procedure, and that writes a chain of thought of length $L$ can be simulated in
time polynomial in $L$ and the context. The lower bounds above therefore bound $L$ from below. Under
CNF-SETH, such a transformer that outputs the Bayes prediction for every context of binarized perceptrons on
$(K\log N)$-sparse data needs $L=2^{\Omega(N)}$ for infinitely many $N$, and under $\lenETH{C}$ already locality $3$
needs $L=2^{N/\polylog N}$ for infinitely many $N$. Under $\LPRG_s$, no such transformer with a polynomial chain of
thought reaches risk below $1/6$ on random local functions, for large $N$, at a context length $m(N)\le\lceil
N^s\rceil-1$ computable in polynomial time (\cref{cor:transformers}). Regression in context, the efficient alternative of \cref{thm:B}, is the kind of
algorithm that transformers are known to implement~\cite{ASA+23,vONR+23,BCW+23}. For discrete task families
with local structure, these results separate the Bayesian explanation of in-context learning from the
algorithmic one, and they are consistent with the departure from the Bayes estimator that~\cite{RPCG23}
observe on diverse task families (\cref{sec:transformers}).

\subsection{Techniques}\label{sec:techniques}

\paragraph{Prediction as a ratio of counts.} Without noise, the posterior is uniform on the version space,
and $p_S(x)$ is the number of consistent descriptions that label $x$ positive divided by the number of all
consistent descriptions. For local classes both are counts of $\kappa$-CNFs~\cite{Li26}. With noise, two
error profiles, of the context and of the context with $(x,1)$ added, determine the profile of the
descriptions that label $x$ positive, and the posterior predictive is a ratio of two polynomials evaluated
at $\eta/(1-\eta)$.

\paragraph{The gadget.} The two-variable construction above keeps the context consistent and moves the
whole difficulty into the posterior. It needs only one more variable than the formula, and one more for the
factor $2$, so the width reduction of~\cite{Sch05,CIP06} in the form of~\cite{Li26} turns it into a
$2^{(1-\gamma)N}$ lower bound. For the length form, fresh variables split the clauses, and clauses that
force them to $0$ when $a$ is false keep the branch $a=0$ a single assignment.

\paragraph{The Bayes risk.} Each mistake of the Bayes predictor at least halves the posterior mass, so
there are at most $N$ mistakes in any episode; this is the halving argument~\cite{BF72,Lit88} with posterior
weights. The Bayes risk does not increase with the context length, because the posterior predictive of a
fixed query is a martingale and the error of the Bayes decision is a concave function of it. Together the
two facts give $N/(m+1)$. With noise, the cumulative log-loss regret of the Bayes mixture, which is at
most $N$, bounds the mistakes through a Kullback--Leibler divergence.

\paragraph{Local Fourier features.} For each input $x$, the label $h_w(x)$ is a function of the at most
$\kappa$ bits of $w$ in $R(x)$, so its Fourier expansion has at most $2^\kappa$ terms, all of degree at most
$\kappa$. Hence $h_w(x)=\langle\Phi(w),\Psi(x)\rangle$ with $\Phi(w)\in\{\pm1\}^{D_\kappa}$, and the class is a
linear class over the features $\Psi$. Linear algebra learns it in the realizable case, and $\ell_1$
regression~\cite{KKMS08} in the agnostic case. For binarized perceptrons and literal disjunctions a halfspace
in the original coordinates suffices.

\paragraph{Next-bit prediction.} An in-context learner for random local functions predicts the last
output of Goldreich's generator from the earlier outputs. By Yao's argument~\cite{Yao82}, its advantage over
$1/2$ is the advantage of a distinguisher.

\subsection{What is new}\label{sec:new}
The realizable Bayes risk bound is classical~\cite{HKS94}, the linearization is the Fourier expansion of a
local function, and next-bit prediction is Yao's. The posterior algorithms use only the statements
of~\cite{Li26}, which in turn use the refutations~\cite{OAI26,Cla26} as black boxes. New are the gadget and
the fine-grained lower bounds for Bayesian inference in context, the comparison with polynomial-time
learning of the same families on the same contexts, the noisy Bayes risk bound in this form, the sample
bound for regression on local Fourier features, the three regimes for random local functions with the
hypothesis $\lenLPRG{c}$ and its refutation below rate $1/2$, and the consequences for transformers.

\subsection{Organization}\label{sec:organization}
\Cref{sec:prelim} fixes the model and imports the results of~\cite{Li26}. \Cref{sec:bayes} gives the
algorithms for Bayesian inference in context and the bound on the Bayes risk. \Cref{sec:hardness} proves the
lower bounds. \Cref{sec:efficient} gives the efficient in-context learners. \Cref{sec:average} treats random
local functions, and \cref{sec:transformers} draws the consequences for transformers. \Cref{sec:related}
discusses related work, and \cref{sec:open} lists open problems. The appendix contains all proofs in
structured form.

\paragraph{AI disclosure.}
This paper was written with Claude Opus~5.5 (Anthropic), working as an agent in Claude Code. The author asked
Claude to propose questions that build on~\cite{Li26}. Claude chose one of them, proved the results and wrote
the text. The gadgets, the linearization and the risk bounds were checked by brute force
on small instances, and separate Claude agents checked the citations and audited the proofs. The author is
responsible for the content.

\section{Preliminaries}\label{sec:prelim}

This section fixes the model of in-context learning, imports the results of~\cite{Li26} that we use, and
states the hypotheses that survive the refutation of ETH.

\subsection{Local classes}\label{sec:local}

We write $\log$ for $\log_2$, $[n]$ for $\{1,\dots,n\}$, and $w|_R$ for the restriction of $w\in\{0,1\}^N$ to
$R\subseteq[N]$. A \emph{clause} is a nonempty set of literals, its \emph{width} is its size, a \emph{CNF} is
a finite set of clauses, and a \emph{$k$-CNF} has clauses of width at most $k$. The \emph{length} of a CNF is
its number of literal occurrences, and $\#F$ is the number of satisfying assignments of $F$ on its declared
variables. Time is measured in the word-RAM model.

\begin{definition}[Local class~{\cite[Definition~2.2]{Li26}}]\label[definition]{def:local}
Let $N,\kappa\ge1$. A \emph{$\kappa$-local class} $\cH$ on a domain $\cX$ assigns to every $x\in\cX$ a set
$R(x)\subseteq[N]$ with $|R(x)|\le\kappa$ and a predicate $f_x\colon\{0,1\}^{R(x)}\to\{0,1\}$, both computable in
time polynomial in $N$ and the length of $x$. A \emph{description} $w\in\{0,1\}^N$ defines
$h_w(x)=f_x(w|_{R(x)})$, and $\cH=\{h_w:w\in\{0,1\}^N\}$.
\end{definition}

\begin{example}[{\cite[Example~2.3]{Li26}}]\label[example]{ex:local}
Let $\cX_k=\{x\in\{-1,0,1\}^n:|\supp(x)|\le k\}$, and describe a sign vector $\sigma\in\{\pm1\}^n$ by the bits
$w_i=(1+\sigma_i)/2$, so that $N=n$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Literal disjunctions} $\LD_k$ on $\cX_k$: $h_\sigma(x)=1$ if and only if $x_i=\sigma_i$ for some
$i\in\supp(x)$. A positive example $x$ is the clause $\bigvee_{i\in\supp(x)}(\sigma_i=x_i)$, so a sample of
positive examples is a $k$-CNF.
\item \emph{Binarized perceptrons} $\BP_k$ on $\cX_k$: $h_\sigma(x)=\ind[\langle\sigma,x\rangle\ge0]$.
\end{enumerate}
Both are $k$-local with $R(x)=\supp(x)$. Random local functions are introduced in \cref{sec:average}.
\end{example}

A \emph{sample} or \emph{context} is a sequence $S=((x_1,y_1),\dots,(x_m,y_m))$ of labeled inputs. Its
\emph{version space} is $\VS(S)=\{w:h_w(x_i)=y_i\text{ for all }i\}$, the \emph{error count} of $w$ is
$e_S(w)=|\{i:h_w(x_i)\ne y_i\}|$, and the \emph{error profile} is
$E_S(V)=\sum_{w\in\{0,1\}^N}V^{e_S(w)}$, a polynomial of degree at most $m$ whose coefficient of $V^j$ counts
the descriptions with exactly $j$ errors.

\subsection{In-context learning}\label{sec:model}

\begin{definition}[Episodes, learners and risk]\label[definition]{def:episode}
A \emph{task family} is a class $\cH=\{h_w:w\in\{0,1\}^N\}$ on $\cX$ together with a distribution $\cD$ on
$\cX$; the \emph{noise rate} is some $\eta\in[0,1/2)$. An \emph{episode} of length $m$ draws a task $w$
uniformly from $\{0,1\}^N$, inputs $x_1,\dots,x_{m+1}$ independently from $\cD$, and independent bits
$\xi_1,\dots,\xi_{m+1}$ with $\Pr[\xi_i=1]=\eta$, and sets $y_i=h_w(x_i)\oplus\xi_i$. Its \emph{context} is
$S=((x_i,y_i))_{i\le m}$, its \emph{query} is $x_{m+1}$ and its \emph{target} is $y_{m+1}$. An
\emph{in-context learner} is an algorithm $A$ that maps a context and a query to a label, possibly using
random bits. Its \emph{risk} at context length $m$ is $R_m(A)=\Pr[A(S,x_{m+1})\ne y_{m+1}]$, the probability
over the episode and the random bits of $A$.
\end{definition}

The prior is uniform on descriptions. For quantized models this is the uniform prior on parameters; the
induced prior on functions need not be uniform. Let $\mu=\eta/(1-\eta)$, with $0^0=1$.

\begin{definition}[Posterior, Bayes and Gibbs predictors]\label[definition]{def:bayes}
For a context $S$, let $\omega_S(w)=\mu^{e_S(w)}$ and $Z_S=\sum_w\omega_S(w)$. If $Z_S>0$, the
\emph{posterior} is $\pi_S(w)=\omega_S(w)/Z_S$, and the \emph{posterior predictive} of a query $x$ is
$p_S(x)=\sum_{w:h_w(x)=1}\pi_S(w)$. The \emph{Bayes in-context predictor} is
$\Bayes(S,x)=\ind[p_S(x)\ge1/2]$. The \emph{Gibbs in-context predictor} $\Gibbs(S,x)$ draws $w$ from $\pi_S$ and
outputs $h_w(x)$. \emph{Bayesian inference in context} is the problem of computing $p_S(x)$ from $S$ and $x$,
and \emph{$\beta$-approximate} Bayesian inference in context asks for a number within $\beta$ of $p_S(x)$.
\end{definition}

For $\eta=0$ the weight $\omega_S$ is the indicator of $\VS(S)$, so $Z_S>0$ exactly when the context is
consistent, and the posterior is uniform on the version space. Contexts that occur in episodes have
$Z_S>0$. In an episode, $\pi_S$ is the conditional distribution of the task given the context, by Bayes'
rule, and the conditional probability that the target is $1$ is
\begin{equation}\label{eq:phat}
\hat p_S(x)=(1-\eta)\,p_S(x)+\eta\,(1-p_S(x)).
\end{equation}
Since $\eta<1/2$, the predictor $\Bayes$ outputs the more likely target. Hence it minimizes the risk.

\begin{restatable}[Bayes decision rule]{lemma}{lembayesrule}\label[lemma]{lem:bayesrule}
For every task family, noise rate and context length $m$, every in-context learner $A$ has
$R_m(A)\ge R_m(\Bayes)$, and $R_m(\Bayes)=\mathbb E[\min\{\hat p_S(x_{m+1}),1-\hat p_S(x_{m+1})\}]$.
\end{restatable}

We write $R^*_m=R_m(\Bayes)$ for the \emph{Bayes risk}. We also use the worst-case guarantee of learning
theory.

\begin{definition}[PAC in-context learners]\label[definition]{def:pac}
An in-context learner $A$ for $\cH$ is \emph{$(\eps,\delta)$-PAC from $m$ examples} if for every
distribution $\cD$ on $\cX$ and every $w$, with probability at least $1-\delta$ over a context of $m$
independent examples $(x,h_w(x))$ with $x\sim\cD$ and over the random bits of $A$, it satisfies
$\Pr_{x\sim\cD}[A(S,x)\ne h_w(x)]\le\eps$. It is \emph{$(\eps,\delta)$-agnostic from $m$ examples} if for
every distribution $\cD'$ on $\cX\times\{0,1\}$, with probability at least $1-\delta$ over a context of $m$
independent examples from $\cD'$, it satisfies $\Pr_{(x,y)\sim\cD'}[A(S,x)\ne y]\le\opt+\eps$, where
$\opt=\min_w\Pr_{(x,y)\sim\cD'}[h_w(x)\ne y]$.
\end{definition}

An $(\eps,\delta)$-PAC learner has risk at most $\eps+\delta$ in every noiseless episode, for every input
distribution, whatever the prior. An $(\eps,\delta)$-agnostic learner has risk at most $\eta+\eps+\delta$ in
every episode with noise rate $\eta$, because for each fixed task the error of $h_w$ itself is $\eta$.

\subsection{Imported results}\label{sec:imported}

We use the refutations of ETH~\cite{OAI26,Cla26} only through the following statements of~\cite{Li26}.
Let $T_\kappa(N)=\min\{2^N,2^{C_1\kappa^2g(N)}\}$, where $g(N)=N\log\log N/\sqrt{\log N}$ for $N\ge16$, $g(N)=1$
for smaller $N$, and $C_1$ is the absolute constant of the counting algorithm of~\cite[Main Theorem and
Corollary~11]{Cla26}.

\begin{fact}[Version spaces are $\kappa$-CNFs~{\cite[Lemma~3.1]{Li26}}]\label[fact]{fact:vscnf}
Given a sample $S$ of size $m$ for a $\kappa$-local class with $N$-bit descriptions, one can compute in time
$\poly(N,m)\cdot2^\kappa$ a $\kappa$-CNF $\Gamma_S$ on the variables $w_1,\dots,w_N$ with at most $m2^\kappa$
clauses such that $\VS(S)$ is the set of satisfying assignments of $\Gamma_S$.
\end{fact}

\begin{fact}[Counting and sampling version spaces~{\cite[Theorem~3.2]{Li26}}]\label[fact]{fact:vs}
Let $\cH$ be $\kappa$-local with $N$-bit descriptions, and let $S$ be a sample of size $m$. Then $|\VS(S)|$
can be computed deterministically in time $\poly(N,m)\cdot2^\kappa\cdot T_\kappa(N)$. If $\VS(S)\ne\emptyset$, a
uniformly random element of $\VS(S)$ can be generated exactly in the same time, given uniform random
integers in $\{0,\dots,M-1\}$ at cost $\poly(\log M)$.
\end{fact}

\begin{fact}[Error profiles~{\cite[Lemma~2.8]{Li26}}]\label[fact]{fact:profile}
Let $\cH$ be $\kappa$-local with $N$-bit descriptions, let $S$ be a sample of size $m$, and let
$s=\max\{4\kappa m,m+1,\kappa^2\}$. The error profile $E_S$ can be computed exactly and deterministically in
time $\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$.
\end{fact}

\begin{fact}[Exponential mechanism~{\cite[Theorem~4.6]{Li26}}]\label[fact]{fact:expmech}
In the setting of \cref{fact:profile}, let $\lambda>0$. One can sample $w$ with probability proportional to
$e^{-\lambda e_S(w)}$ in time $\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$, given exact samples from explicitly
given distributions on $\{0,\dots,m\}$. Without exact sampling, the output distribution is within
statistical distance $\nu$ of the target for any $\nu\ge2^{-\poly(N,m)}$, in the same time.
\end{fact}

\Cref{fact:expmech} is~\cite[Theorem~4.6]{Li26} with privacy parameter $2\lambda$, since the score there is
$m$ times the empirical error, that is $e_S(w)$. Its algorithm samples an error count $j$ with probability proportional to
$c_je^{-\lambda j}$, where $c_j$ is the coefficient of $V^j$ in $E_S$, and then a uniform description with
exactly $j$ errors.

\begin{fact}[Perceptron gadget~{\cite[Lemma~3.3]{Li26}}]\label[fact]{fact:gadget}
Let $k\ge1$ and $p=\max\{1,k-2\}$. Given a $k$-CNF $\Gamma$ on $z_1,\dots,z_n$ with $M$ clauses, none of them
tautological, one can compute in polynomial time a sample $S_\Gamma$ of $M+p$ examples in
$\{-1,0,1\}^{n+p}$, all labeled $1$ and each with support of size at most $\max\{2k-2,2\}$, such that a sign
vector $\sigma$ is consistent with $S_\Gamma$ as a binarized perceptron if and only if
$\sigma_{n+1}=\dots=\sigma_{n+p}=1$ and the assignment $z_i=\ind[\sigma_i=1]$ satisfies $\Gamma$.
\end{fact}

\begin{fact}[Width reduction~{\cite[Corollary~3.6]{Li26}}]\label[fact]{fact:logsat}
Under \cref{hyp:cnfseth}, for every $\gamma\in(0,1)$ there are $K',c'$ such that $k$-SAT with $k\le K'\log
n$ cannot be solved in time $O(2^{(1-\gamma)n})$ by a randomized algorithm with error probability at most
$1/3$, even on instances with at most $n^{c'}$ clauses. Under \cref{hyp:cnfeth}, there are $K',c',\rho>0$
such that $k$-SAT with $k\le K'\log n$ and at most $n^{c'}$ clauses cannot be solved in time $O(2^{\rho n})$.
\end{fact}

We also use the standard sample sizes for classes of VC dimension $d$, finite or
infinite~\cite{BEHW89,SSBD14}. There are absolute constants $C_0,C_B\ge1$ such that, with probability at
least $1-\delta$ over $m$ independent examples, the following hold.

\begin{fact}[Sample sizes]\label[fact]{fact:samples}
Let $\mathcal G$ be a class of VC dimension $d\ge1$.
\begin{enumerate}[label=(\alph*)]
\item If $m\ge\mVC(d,\eps,\delta):=C_B(d\log(2/\eps)+\log(2/\delta))/\eps$ and the examples are labeled by
some $g^*\in\mathcal G$, every $g\in\mathcal G$ consistent with them has error at most $\eps$.
\item If $m\ge\mUC(d,\eps,\delta):=C_0(d+\ln(1/\delta))/\eps^2$, every $g\in\mathcal G$ has empirical error
within $\eps/2$ of its error.
\end{enumerate}
\end{fact}

\subsection{Hypotheses}\label{sec:hyp}

The new algorithms need bounded clause width or linear total size, and the following hypotheses concern
the opposite regime~\cite{Li26}. All are stated for randomized algorithms with error probability at most
$1/3$.

\begin{hypothesis}[CNF-SETH]\label[hypothesis]{hyp:cnfseth}
For every $\gamma>0$ there is $c>0$ such that satisfiability of CNF formulas with $n$ variables and at most
$n^c$ clauses, of arbitrary width, cannot be decided in time $O(2^{(1-\gamma)n})$.
\end{hypothesis}

\begin{hypothesis}[CNF-ETH]\label[hypothesis]{hyp:cnfeth}
There are $c,\rho>0$ such that satisfiability of CNF formulas with $n$ variables and at most $n^c$ clauses
cannot be decided in time $O(2^{\rho n})$.
\end{hypothesis}

\begin{hypothesis}[Length form of ETH at rate $C$~{\cite[Hypothesis~2.14]{Li26}}]\label[hypothesis]{hyp:leneth}
For $C>0$, the hypothesis $\lenETH{C}$ states that no randomized algorithm decides satisfiability of every
CNF formula of length $L$ in time $2^{L/(\log L)^C}$, for all sufficiently large $L$.
\end{hypothesis}

The new algorithms decide SAT of length $L$ in time $2^{O(L/\sqrt{\log L})}$, so $\lenETH{C}$ is false for
$C<1/2$ and open for $C\ge1/2$~\cite{Li26}. It is the instance with an explicit rate of the polylog-slack
hypotheses of~\cite{CRTY23}. CNF-SETH and CNF-ETH are not contradicted by the new algorithms, and by width
reduction their hard instances may be taken to have width $O(\log n)$ (\cref{fact:logsat}). The local
pseudorandom generator hypotheses of \cref{sec:average} complete the list.

\section{Bayesian inference in context}\label{sec:bayes}

This section shows that the Bayes and Gibbs in-context predictors of a local class are counting
problems, and that they are statistically efficient for every class with short descriptions.

\subsection{Algorithms}\label{sec:bayesalg}

Without noise, the posterior is uniform on the version space, and the posterior predictive is a ratio of
two version-space sizes. With noise, it is a ratio of two weighted sums, and two error profiles determine
both.

\begin{restatable}[Bayesian inference in context for local classes]{theorem}{thmbayesalg}\label{thm:bayesalg}
Let $\cH$ be $\kappa$-local with $N$-bit descriptions, let $S$ be a context of size $m$, and let $x$ be a
query.
\begin{enumerate}[label=(\alph*)]
\item\label{it:noiseless} \emph{Without noise.} If $\VS(S)\ne\emptyset$, then $p_S(x)$ and $\Bayes(S,x)$ can
be computed exactly and deterministically in time $\poly(N,m)\cdot2^\kappa\cdot T_\kappa(N)$, and the Gibbs
predictor can be run exactly in the same time, given uniform random integers. This is $\poly(m)\cdot2^{o(N)}$
when $\kappa=o((\log N)^{1/4}/\sqrt{\log\log N})$.
\item\label{it:noisy} \emph{With noise.} Let $\eta=a/b$ for integers $0<a$, $2a<b$, and let
$s=\max\{4\kappa(m+1),m+2,\kappa^2\}$. Then $p_S(x)$ and $\Bayes(S,x)$ can be computed exactly in time
$\poly(N,m,\log b)\cdot2^{O(s/\sqrt{\log s})}$, and the Gibbs predictor can be run in the same time, exactly
given exact samples from explicitly given distributions on
$\{0,\dots,m\}$, and otherwise within statistical distance $\nu$ for any $\nu\ge2^{-\poly(N,m)}$. For
$m\ge\max\{\kappa,2\}$ the time is $\poly(N,m,\log b)\cdot2^{O(\kappa m/\sqrt{\log m})}$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
For~\ref{it:noiseless}, append the example $(x,1)$ to $S$ to obtain $S^+$. Then
$p_S(x)=|\VS(S^+)|/|\VS(S)|$, and \cref{fact:vs} computes both counts; Gibbs sampling is uniform sampling
from $\VS(S)$. For~\ref{it:noisy}, write $a_j$ and $b_j$ for the numbers of descriptions with $e_S(w)=j$ and
$h_w(x)=1$, respectively $h_w(x)=0$. The coefficient of $V^j$ is $a_j+b_j$ in $E_S$ and $a_j+b_{j-1}$ in
$E_{S^+}$, so the two profiles of \cref{fact:profile} determine all $a_j$ and $b_j$ recursively, starting
from $b_{-1}=0$. Then $p_S(x)=\sum_ja_j\mu^j/\sum_j(a_j+b_j)\mu^j$. Gibbs sampling is \cref{fact:expmech}
with $e^{-\lambda}=\mu$ (\cref{app:bayes}).
\end{proof}

The same reduction runs in the other direction: \cref{sec:hardness} turns $\#k$-SAT into exact Bayesian
inference in context. For the upper bound, any algorithm for $\#\kappa$-SAT can replace \cref{fact:vs}.

\begin{restatable}[Bayesian inference from counting]{corollary}{corfromcount}\label[corollary]{cor:fromcount}
If $\#\kappa$-SAT on $N$ variables with $M$ clauses can be solved in time $T(N,M)$, with $T$ nondecreasing,
then noiseless Bayesian inference in context for every $\kappa$-local class with $N$-bit descriptions takes
time $2T(N,(m+1)2^\kappa)+\poly(N,m)\cdot2^\kappa$ on consistent contexts of size $m$.
\end{restatable}

\begin{proof}[Proof sketch]
By \cref{fact:vscnf}, $\VS(S)$ and $\VS(S^+)$ are the solution sets of $\kappa$-CNFs with at most
$(m+1)2^\kappa$ clauses (\cref{app:bayes}).
\end{proof}

\subsection{The Bayes risk}\label{sec:risk}

The Bayes in-context predictor learns every class with short descriptions from few examples. The bound
needs no locality.

\begin{restatable}[Bayes risk]{theorem}{thmrisk}\label{thm:risk}
Let $\cH=\{h_w:w\in\{0,1\}^N\}$ be any class, $\cD$ any input distribution and $\eta\in[0,1/2)$ the noise
rate. Let $\Hb(\eta)=-\eta\log\eta-(1-\eta)\log(1-\eta)$, with $\Hb(0)=0$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:mono} $R^*_{m+1}\le R^*_m$ for every $m\ge0$.
\item\label{it:bound} $R^*_m\le\eta+\dfrac{(1-2\eta)N}{(1-\Hb(\eta))(m+1)}$ for every $m\ge0$. In particular,
without noise $R^*_m\le N/(m+1)$.
\item\label{it:gibbs} Without noise, the Gibbs predictor has risk at most $2R^*_m\le2N/(m+1)$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
For~\ref{it:mono}, fix the query. Its posterior predictive $\hat p$ of \eqref{eq:phat} is a martingale as
examples are added to the context, and the Bayes error $\min\{\hat p,1-\hat p\}$ is a concave function of
$\hat p$; Jensen's inequality gives the claim. For~\ref{it:bound} without noise, run the Bayes predictor on
the examples of an episode in order. Each mistake leaves at most half of the version space, which starts with
$2^N$ elements and always contains the task, so every episode has at most $N$ mistakes among its first $m+1$
rounds. The expected number of these mistakes is $\sum_{t=0}^{m}R^*_t\ge(m+1)R^*_m$ by~\ref{it:mono}. With
noise, the log-loss regret of the Bayes mixture against the task is at most $N$ bits, so the expected
Kullback--Leibler divergences between the true label distribution and the predictive sum to at most $N$. A
mistake of $\Bayes$ against $h_w(x)$ costs at least $1-\Hb(\eta)$ bits of divergence and adds $1-2\eta$ to the
error. For~\ref{it:gibbs}, the Gibbs error at a query is $2p(1-p)\le2\min\{p,1-p\}$ (\cref{app:bayes}).
\end{proof}

Without noise, the halving argument behind~\ref{it:bound} is that of~\cite{BF72,Lit88}, with posterior
weights, and bounds of this kind on the Bayes and Gibbs learning curves go back to Haussler, Kearns and
Schapire~\cite{HKS94}. So the Bayes in-context predictor has risk $\eps$ from $N/\eps$ examples, for every
class with $N$-bit descriptions and every input distribution, and \cref{thm:bayesalg} computes it in time
$2^{o(N)}$ for local classes of small locality. The next section shows that, up to the rate of SAT, this
computation cannot be avoided.

\section{The hardness of Bayesian inference in context}\label{sec:hardness}

The lower bounds rest on one gadget. It turns a CNF into a context that is consistent for every formula,
together with a query whose posterior predictive reveals whether the formula is satisfiable.

\subsection{The gadget}\label{sec:gadget}

\begin{restatable}[Bayes gadget]{lemma}{lembayesgadget}\label[lemma]{lem:bayesgadget}
Let $k\ge1$, and let $F$ be a $k$-CNF on $z_1,\dots,z_n$ with $M$ clauses, none of them tautological. Let
$\Gamma_F$ be the CNF on $z_1,\dots,z_n,a,u$ with the clauses
\[
\neg a\vee C\quad(C\in F),\qquad a\vee\neg z_i\quad(i\in[n]),\qquad a\vee\neg u .
\]
Then $\Gamma_F$ is a $(k+1)$-CNF with $M+n+1$ clauses, none of them tautological. It has $2\#F+1$ satisfying
assignments, and exactly $2\#F$ of them set $a=1$.
\end{restatable}

\begin{proof}[Proof sketch]
If $a=1$, every clause $a\vee\cdot$ holds, the clauses $\neg a\vee C$ reduce to $F$, and $u$ is free: $2\#F$
assignments. If $a=0$, the clauses $\neg a\vee C$ hold and the others force $z=0$ and $u=0$: one assignment
(\cref{app:hardness}).
\end{proof}

A positive example of literal disjunctions is a clause (\cref{ex:local}(a)), and \cref{fact:gadget} turns a
CNF into a sample of binarized perceptrons with the same solutions. The query $e_a$, the unit vector of the
coordinate of $a$, is labeled $1$ exactly by the descriptions with $a=1$, in both classes.

\begin{restatable}[Bayes contexts]{lemma}{lembayescontexts}\label[lemma]{lem:bayescontexts}
Let $k\ge2$, and let $F$ be a $k$-CNF on $n$ variables with $M$ clauses, none of them tautological. One can
compute in polynomial time:
\begin{enumerate}[label=(\alph*)]
\item a context $S^{\LD}_F$ of $M+n+1$ positive examples of $\LD_{k+1}$ in dimension $n+2$, and
\item a context $S^{\BP}_F$ of $M+n+k$ positive examples of $\BP_{2k}$ in dimension $n+k+1$,
\end{enumerate}
both consistent, such that the query $e_a$ has posterior predictive $p_S(e_a)=2\#F/(2\#F+1)$ in both. In
particular $p_S(e_a)=0$ if $F$ is unsatisfiable, $p_S(e_a)\ge2/3$ otherwise, and $\#F=p_S(e_a)/(2(1-p_S(e_a)))$.
\end{restatable}

\begin{proof}[Proof sketch]
For~(a), take the positive examples of the clauses of $\Gamma_F$. For~(b), apply \cref{fact:gadget} to
$\Gamma_F$, a $(k+1)$-CNF, with $p=k-1$ padding coordinates. In both, the version space is in bijection with
the satisfying assignments of $\Gamma_F$, the posterior is uniform on it, and the query is labeled by $a$
(\cref{app:hardness}).
\end{proof}

For the length form of ETH we need locality $3$ and dimension linear in the length of the formula. Splitting
clauses changes the number of solutions, but not whether there is one, and that suffices.

\begin{restatable}[Bayes contexts by length]{lemma}{lemlengthgadget}\label[lemma]{lem:lengthgadget}
Given a CNF $F$ of length $L\ge1$, one can compute in polynomial time a consistent context of positive
examples of $\LD_3$ in dimension $N\le3L+2$, with at most $\min\{5L+1,36N^2\}$ examples, such that the query
$e_a$ has posterior predictive $0$ if $F$ is unsatisfiable and at least $2/3$ otherwise. The same holds for
$\BP_4$ in dimension $N+1$, with one more example.
\end{restatable}

\begin{proof}[Proof sketch]
Split $F$ into an equisatisfiable $3$-CNF $F'$ with at most $2L$ variables and at most $L$ clauses. Replace
each clause $C$ of $F'$ by $\neg a\vee C$ if $|C|\le2$. If $C=\ell_1\vee\ell_2\vee\ell_3$, use a fresh variable
$y_C$ and the clauses $\neg a\vee\ell_1\vee y_C$, $\neg y_C\vee\ell_2\vee\ell_3$ and $a\vee\neg y_C$. Add
$a\vee\neg z$ for every variable $z$ of $F'$ and $a\vee\neg u$. If $a=0$, all variables are forced to $0$,
which satisfies every clause; if $a=1$, the clauses for $C$ have a solution in $y_C$ exactly when $C$ holds,
and $u$ is free. So the branch $a=1$ has no assignment or at least two, and the branch $a=0$ has one
(\cref{app:hardness}).
\end{proof}

\subsection{Lower bounds}\label{sec:lower}

\begin{restatable}[Hardness of Bayesian inference in context]{theorem}{thmhardness}\label{thm:hardness}
\begin{enumerate}[label=(\alph*)]
\item\label{it:seth} Assume \cref{hyp:cnfseth}. For every $\gamma\in(0,1)$ there are $K$ and $c_\gamma$ such
that no randomized algorithm with error probability at most $1/3$ does the following in time
$O(2^{(1-\gamma)N})$: given a consistent context of at most $N^{c_\gamma}$ positive examples of
$\BP_{\lceil K\log N\rceil}$ in dimension $N$ and a query, output a number within $1/4$ of the posterior
predictive. The same holds for $\LD_{\lceil K\log N\rceil}$, for computing $\Bayes(S,x)$, and for running the
Gibbs predictor exactly or within statistical distance $1/6$. Under \cref{hyp:cnfeth}, there are
$K,c_\gamma,\rho>0$ with the same statements for time $O(2^{\rho N})$.
\item\label{it:len} Assume $\lenETH{C}$, and let $\theta>0$. No randomized algorithm with error probability
at most $1/3$ outputs, for every consistent context of at most $36N^2$ positive examples of $\LD_3$ in
dimension $N$ and every query, a number within $1/4$ of the posterior predictive in time
$2^{N/(\log N)^{C+\theta}}$. The same holds for $\BP_4$, for computing $\Bayes(S,x)$, and for running the Gibbs
predictor exactly or within statistical distance $1/6$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
For~\ref{it:seth}, take a $k$-CNF with $k=\lfloor K'\log n\rfloor$ and at most $n^{c'}$ clauses from
\cref{fact:logsat} for $\gamma/2$, and build $S^{\BP}_F$. Its dimension is $N\le n+K'\log n+1$ and its
sparsity is $2k\le K\log N$. A number within $1/4$ of $p_S(e_a)$ is at most $1/4$ if $F$ is unsatisfiable and
at least $5/12$ otherwise, and $\Bayes(S,e_a)=1$ exactly when $F$ is satisfiable. An algorithm in time
$O(2^{(1-\gamma)N})$ would decide the formula in time $O(2^{(1-\gamma/2)n})$. For~\ref{it:len}, use
\cref{lem:lengthgadget}: a time bound $2^{N/(\log N)^{C+\theta}}$ at $N\le3L+2$ is at most $2^{L/(\log L)^C}$ for
large $L$ (\cref{app:hardness}).
\end{proof}

Together with \cref{thm:bayesalg}, the theorem fixes the exponent of Bayesian inference in context at
constant locality, up to polylogarithmic factors.

\begin{corollary}[Bayesian inference in context is SAT by length]\label[corollary]{cor:twosided}
Let $\kappa\ge3$ be a constant. Without noise, Bayesian inference in context for $\kappa$-local classes takes
time $\poly(m)\cdot2^{O(N\log\log N/\sqrt{\log N})}$ for every context length $m$. Under $\lenETH{C}$, for
every $\theta>0$, approximating it within $1/4$ needs time $2^{N/(\log N)^{C+\theta}}$ already for $\LD_3$ on
contexts of at most $36N^2$ examples.
\end{corollary}

\begin{proof}
The upper bound is \cref{thm:bayesalg}\ref{it:noiseless} with $\kappa$ constant, and the lower bound is
\cref{thm:hardness}\ref{it:len}, since $\LD_3$ is $\kappa$-local for every $\kappa\ge3$.
\end{proof}

Exact Bayesian inference in context computes $\#F$ through \cref{lem:bayescontexts}, so it is equivalent to
counting, as consistency is equivalent to satisfiability~\cite[Theorem~3.4]{Li26}.

\begin{restatable}[Bayesian inference in context is $\#\kappa$-SAT]{theorem}{thmbayesequiv}\label{thm:bayesequiv}
Let $k\ge2$, and let $T,T'$ be nondecreasing time bounds.
\begin{enumerate}[label=(\roman*)]
\item If $\#k$-SAT on $n$ variables with $M$ clauses can be solved in time $T(n,M)$, then noiseless Bayesian
inference in context for $k$-local classes with $N$-bit descriptions takes time
$2T(N,(m+1)2^k)+\poly(N,m)\cdot2^k$ on consistent contexts of size $m$.
\item If noiseless Bayesian inference in context for $\BP_{2k}$, on consistent contexts of size $m$ in
dimension $n$, can be done exactly in time $T'(n,m)$, then $\#k$-SAT on $n$ variables with $M$ clauses can be
solved in time $T'(n+k+1,M+n+k)+\poly(n,M)$.
\end{enumerate}
\end{restatable}

\begin{proof}
Part~(i) is \cref{cor:fromcount}. For~(ii), delete tautological clauses, which changes no count, build
$S^{\BP}_F$ by \cref{lem:bayescontexts}, compute $p=p_S(e_a)<1$, and output $p/(2(1-p))$.
\end{proof}

The hard contexts are consistent, so the lower bounds do not come from deciding consistency, which is
trivial for them. They are, however, atypical for the prior: all their labels are positive, and a random
task labels them so only with probability $(2\#F+1)/2^N$. The bounds therefore concern Bayesian inference
in context on every context, the guarantee that the Bayesian explanation of in-context learning attributes
to a trained model, and not the Bayes risk on typical episodes. \Cref{sec:average} treats the latter.

\section{Efficient in-context learning}\label{sec:efficient}

This section shows that learning in context is cheap for local classes when Bayes-optimality is not
required. For the families of the lower bounds a halfspace suffices, and every local class is a linear
class over local Fourier features.

\subsection{The hard families are halfspaces}\label{sec:lp}

\begin{restatable}[Halfspace forms]{proposition}{prophalfspace}\label[proposition]{prop:halfspace}
Let $\sigma\in\{\pm1\}^n$ and $x\in\{-1,0,1\}^n$ with $r=|\supp(x)|$. Then
$h^{\BP}_\sigma(x)=\ind[\langle\sigma,x\rangle\ge0]$ and $h^{\LD}_\sigma(x)=\ind[\langle\sigma,x\rangle+r-2\ge0]$.
If $h^{\BP}_\sigma(x)=0$ then $\langle\sigma,x\rangle\le-1$, and if $h^{\LD}_\sigma(x)=0$ then
$\langle\sigma,x\rangle+r-2=-2$.
\end{restatable}

\begin{proof}[Proof sketch]
The first form is the definition, and $\langle\sigma,x\rangle$ is an integer. For literal disjunctions, if
$t$ coordinates of $\supp(x)$ agree with $\sigma$, then $\langle\sigma,x\rangle=t-(r-t)$, so $t\ge1$ if and
only if $\langle\sigma,x\rangle+r-2\ge0$, and $t=0$ gives $-2$ (\cref{app:efficient}).
\end{proof}

Let $c(x)=0$ for binarized perceptrons and $c(x)=|\supp(x)|-2$ for literal disjunctions. The in-context
learner $\Alp$ solves the linear program
\begin{equation}\label{eq:lp}
\langle v,x_i\rangle+c(x_i)\ge0\ \text{ if }y_i=1,\qquad\langle v,x_i\rangle+c(x_i)\le-1\ \text{ if }y_i=0
\qquad(i\le m)
\end{equation}
over $v\in\R^n$ and predicts $\ind[\langle v,x\rangle+c(x)\ge0]$; if the program is infeasible it predicts
$0$.

\begin{restatable}[Linear programming in context]{theorem}{thmlp}\label{thm:lp}
For every $k\le n$, the in-context learner $\Alp$ for $\BP_k$ and for $\LD_k$ runs in time $\poly(n,m)$ and is
$(\eps,\delta)$-PAC from $\mVC(n+1,\eps,\delta)$ examples, which is $O((n\log(1/\eps)+\log(1/\delta))/\eps)$. Its
risk in every noiseless episode, for every input distribution, is $O(n\log m/m)$.
\end{restatable}

\begin{proof}[Proof sketch]
If the context is consistent with $\sigma$, then $v=\sigma$ is feasible by \cref{prop:halfspace}, and every
feasible $v$ classifies the context correctly. The classifiers
$x\mapsto\ind[\langle v,x\rangle+c(x)\ge0]$ are homogeneous halfspaces on $(x,c(x))\in\R^{n+1}$ with last
coefficient $1$, a class of VC dimension at most $n+1$, so \cref{fact:samples}(a) applies. For the risk, take
$\eps=C_B(n+2)\log(2m)/m$ and $\delta=1/m$ (\cref{app:efficient}).
\end{proof}

On the families of \cref{thm:hardness}\ref{it:seth}, the comparison is now complete.

\begin{corollary}[The price of Bayes-optimality]\label[corollary]{cor:price}
Assume \cref{hyp:cnfseth}, let $\gamma\in(0,1)$, and let $K$ and $c_\gamma$ be as in
\cref{thm:hardness}\ref{it:seth}. Consider $\BP_{\lceil K\log N\rceil}$ in dimension $N$.
\begin{enumerate}[label=(\alph*)]
\item The learner $\Alp$ runs in polynomial time and has risk $O(N\log m/m)$ in every noiseless episode.
\item The Bayes predictor has risk at most $N/(m+1)$ (\cref{thm:risk}).
\item No randomized algorithm computes the Bayes predictor, or a number within $1/4$ of the posterior
predictive, on all consistent contexts of size at most $N^{c_\gamma}$ in time $O(2^{(1-\gamma)N})$.
\end{enumerate}
The same holds for $\LD_{\lceil K\log N\rceil}$, and, with $\lenETH{C}$, time $2^{N/(\log N)^{C+\theta}}$ and contexts
of at most $36N^2$ examples in~(c), for $\LD_3$.
\end{corollary}

So for these families a polynomial-time in-context learner matches the sample efficiency of the Bayes
predictor up to a factor $\log m$, while the Bayes predictor itself costs time $2^{(1-\gamma)N}$. In the
language of~\cite{Li26}, the locality principle governs proper learning and Bayesian computation, but not
improper learning: proper PAC learning of $\BP_{\lceil K\log N\rceil}$ at inverse-polynomial accuracy needs time
$2^{(1-\gamma)N}$ under CNF-SETH~\cite[Theorem~3.8]{Li26}, and $\Alp$ is improper.

\subsection{Local classes are linear}\label{sec:linear}

For a general local class no halfspace in the input coordinates need exist, but a linear form in local
Fourier features always does. For $T\subseteq[N]$ let $\chi_T(w)=\prod_{i\in T}(-1)^{w_i}$, and let
$D_\kappa=D_\kappa(N)=\sum_{j=0}^{\kappa}\binom Nj$.

\begin{restatable}[Local Fourier features]{theorem}{thmlinear}\label{thm:linear}
Let $\cH$ be $\kappa$-local with $N$-bit descriptions. For $x\in\cX$ and $T\subseteq[N]$ with $|T|\le\kappa$,
let
\[
\psi_T(x)=2^{-|R(x)|}\sum_{\beta\in\{0,1\}^{R(x)}}f_x(\beta)\,\chi_T(\beta)\quad\text{if }T\subseteq R(x),
\qquad\psi_T(x)=0\quad\text{otherwise},
\]
and let $\Psi(x)=(\psi_T(x))_{|T|\le\kappa}$ and $\Phi(w)=(\chi_T(w))_{|T|\le\kappa}$, vectors of dimension
$D_\kappa$. Then $h_w(x)=\langle\Phi(w),\Psi(x)\rangle$ for all $w$ and $x$. The vector $\Psi(x)$ has at most
$2^{|R(x)|}$ nonzero entries, all in $2^{-\kappa}\Z$, and it can be computed in time $\poly(N,|x|)\cdot\kappa2^\kappa$.
For $1\le\kappa\le N$, $D_\kappa\le(eN/\kappa)^\kappa$.
\end{restatable}

\begin{proof}[Proof sketch]
This is the Fourier expansion of $f_x$ on the cube $\{0,1\}^{R(x)}$~\cite{ODo14}, and
$\chi_T(w|_{R(x)})=\chi_T(w)$ for $T\subseteq R(x)$. The coefficients come from $2^{|R(x)|}$ evaluations of
$f_x$ and a fast Walsh--Hadamard transform (\cref{app:efficient}).
\end{proof}

The learner $\Alin$ solves the linear system $\langle v,\Psi(x_i)\rangle=y_i$ ($i\le m$) over $\Q$ by Gaussian
elimination and predicts $\ind[\langle v,\Psi(x)\rangle\ge1/2]$; if the system has no solution it predicts
$0$. The learner $\Aone$ minimizes $\sum_{i\le m}|\langle v,\Psi(x_i)\rangle-y_i|$ over $v\in\R^{D_\kappa}$ by
linear programming, then chooses $\theta\in[0,1]$ to minimize the number of errors of
$x\mapsto\ind[\langle v,\Psi(x)\rangle\ge\theta]$ on the context, and predicts with that classifier. This is the
$\ell_1$ regression of~\cite{KKMS08}.

\begin{restatable}[Regression in context]{theorem}{thmregression}\label{thm:regression}
Let $\cH$ be $\kappa$-local with $N$-bit descriptions.
\begin{enumerate}[label=(\alph*)]
\item\label{it:alin} $\Alin$ is $(\eps,\delta)$-PAC from $\mVC(D_\kappa+1,\eps,\delta)$ examples.
\item\label{it:aone} $\Aone$ is $(\eps,\delta)$-agnostic from $\mUC(D_\kappa+1,\eps,\delta)$ examples. In an episode
with noise rate $\eta$, its risk is at most $\eta+\eps+\delta$.
\item Both run in time $\poly(N,m,D_\kappa)\cdot2^\kappa$. This is polynomial for constant $\kappa$, it is
$N^{O(\log N)}$ for $\kappa=O(\log N)$, and it is $2^{o(N)}$ times a polynomial in $m$ whenever
$\kappa\log(eN/\kappa)=o(N)$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
For~\ref{it:alin}, $v=\Phi(w)$ solves the system, every solution is consistent with the context, and the
thresholded linear forms over $\Psi$ have VC dimension at most $D_\kappa+1$. For~\ref{it:aone}, for a
threshold $\theta$ uniform in $[0,1]$ the expected error of $\ind[z\ge\theta]$ against $y\in\{0,1\}$ is at
most $|z-y|$, so the chosen classifier has at most as many errors on the context as the best $h_w$, whose
linear form $\Phi(w)$ is feasible for the regression. Uniform convergence over the thresholded linear forms,
which contain every $h_w$, finishes the proof (\cref{app:efficient}).
\end{proof}

\begin{remark}[Improper learning of local classes]\label[remark]{rem:improper}
\Cref{thm:regression} uses no algorithm for SAT. Improper learning of local classes was polynomial at
constant locality before the refutation of ETH, and it stays quasi-polynomial at logarithmic locality, where
proper learning needs time $2^{(1-\gamma)N}$ under CNF-SETH~\cite{Li26}. From below, parities on a fixed set of
$\kappa$ description bits form a $\kappa$-local class, and agnostic learning them under uniform inputs with
constant noise rate is learning parity with noise on $\kappa$ bits. The best known algorithm for it runs in
time $2^{O(\kappa/\log\kappa)}$~\cite{BKW03}. If no algorithm is faster than $2^{\Omega(\kappa/\log\kappa)}$, then
for $\kappa=N^{\Omega(1)}$ the time of improper agnostic learning of $\kappa$-local classes lies between
$2^{\Omega(\kappa/\log\kappa)}$ and $N^{O(\kappa)}=2^{O(\kappa\log N)}$, so its exponent is $\kappa$ up to
polylogarithmic factors. Improper learning is governed by the locality itself, proper learning and Bayesian
inference by the rate of $\kappa$-SAT on $N$ variables.
\end{remark}

The price of these learners is in the examples: $\Alin$ needs about $D_\kappa\approx N^\kappa$ of them, where the
Bayes predictor needs $N$. \Cref{sec:average} shows that for random local functions some such price is
unavoidable for every efficient learner.

\section{The average case: random local functions}\label{sec:average}

The lower bounds of \cref{sec:hardness} concern atypical contexts. On typical episodes, the question is
whether an efficient learner can reach the Bayes risk. For random local functions it cannot, at the context
lengths where the Bayes predictor already succeeds, unless Goldreich's generator is insecure.

\subsection{Random local functions and Goldreich's generator}\label{sec:goldreich}

\begin{definition}[Random local functions]\label[definition]{def:rl}
Let $k\ge2$ and $P\colon\{0,1\}^k\to\{0,1\}$. Let $\cX^{(k)}_N$ be the set of $k$-tuples of distinct indices in
$[N]$, and let $\cD_k$ be the uniform distribution on it. The class $\RL_P$ on $\cX^{(k)}_N$ has the
hypotheses $h_w(\tau)=P(w_{\tau_1},\dots,w_{\tau_k})$ for $w\in\{0,1\}^N$. It is $k$-local with
$R(\tau)=\{\tau_1,\dots,\tau_k\}$. Goldreich's generator with $m$ outputs maps $w$ and $\tau_1,\dots,\tau_m$ to
$G_{P,m}(\tau;w)=(h_w(\tau_1),\dots,h_w(\tau_m))$~\cite{Gol00}.
\end{definition}

So an episode of the task family $(\RL_P,\cD_k)$ without noise is a run of Goldreich's generator with $m+1$
outputs: the context is the first $m$ outputs with their tuples, and the target is the last output.

Security is asymptotic: a fixed algorithm must fail for all large $N$. (For a single $N$, an algorithm that
stores the finite image of the generator distinguishes it quickly, so a statement about all algorithms of a
given running time at one $N$ would be false.)

\begin{definition}[Pseudorandomness]\label[definition]{def:prg}
Let $m=m(N)$. The \emph{advantage} of a probabilistic algorithm $A$ against $G_{P,m}$ at dimension $N$ is
\[
\mathrm{adv}_A(N)=\bigl|\Pr[A(\tau,G_{P,m}(\tau;w))=1]-\Pr[A(\tau,b)=1]\bigr|,
\]
where $\tau$ is uniform in $(\cX^{(k)}_N)^m$, $w$ is uniform in $\{0,1\}^N$, and $b$ is uniform in $\{0,1\}^m$. For
a function $T=T(N)$, the generator $G_{P,m}$ is \emph{$T$-pseudorandom} if every probabilistic algorithm whose
running time on inputs of dimension $N$ is at most $T(N)$ for all sufficiently large $N$ has advantage at most
$1/3$ at all sufficiently large $N$.
\end{definition}

A distinguisher for $G_{P,m'}$ with $m'\le m$ yields one for $G_{P,m}$ with the same advantage, because it can
ignore the last outputs: the first $m'$ outputs of $G_{P,m}$, with their tuples, are distributed as those of
$G_{P,m'}$, and a prefix of a uniform string is uniform. Pseudorandomness of random local functions is a
central hypothesis of cryptography in $\mathrm{NC}^0$; see the survey~\cite{App16}. At polynomial stretch
$m=N^s$ it needs predicates that are uncorrelated with all parities of few inputs, and for a predicate
uncorrelated with all parities of fewer than $t$ inputs, sum-of-squares and statistical-query lower bounds
support it up to stretch $N^{\Omega(t)}$~\cite{OW14,KMOW17,FPV18}. We use two forms of the hypothesis. The first,
for every $s>1$, is Assumption~1 of Daniely and Vardi~\cite{DV21}, which they use to prove the hardness of
improper PAC learning for DNF formulas, intersections of halfspaces and other classes.

\begin{hypothesis}[$\LPRG_s$]\label[hypothesis]{hyp:lprg}
For a constant $s>1$: there are $k\ge2$ and $P\colon\{0,1\}^k\to\{0,1\}$ such that $G_{P,\lceil N^s\rceil}$ is
$T$-pseudorandom for every polynomial $T$.
\end{hypothesis}

\begin{hypothesis}[$\lenLPRG{c}$]\label[hypothesis]{hyp:lenlprg}
For a constant $c>0$: there are $k\ge2$, $P\colon\{0,1\}^k\to\{0,1\}$ and $\alpha_0\ge2$ such that for every
constant $\alpha\ge\alpha_0$, the generator $G_{P,\lceil\alpha N\rceil}$ is $2^{N/(\log N)^c}$-pseudorandom.
\end{hypothesis}

The second hypothesis is the analogue of $\lenETH{C}$ for random local functions at linear stretch. Like
$\lenETH{C}$, the new algorithms refute it below rate $1/2$.

\begin{restatable}[$\lenLPRG{c}$ fails below rate $1/2$]{proposition}{proplprgfalse}\label[proposition]{prop:lprgfalse}
For every $k\ge2$, every $P$, every constant $\alpha\ge2$ and every $c<1/2$, there is a deterministic algorithm
that runs in time at most $2^{N/(\log N)^c}$ for large $N$ and has advantage at least $1-2^{-N}$ against
$G_{P,\lceil\alpha N\rceil}$ at every $N$. Hence $\lenLPRG{c}$ is false for every $c<1/2$.
\end{restatable}

\begin{proof}[Proof sketch]
Given $(\tau,z)$, decide whether the context $((\tau_j,z_j))_{j}$ is consistent with $\RL_P$, by
\cref{fact:vs} in time $\poly(N)\cdot2^{O(k^2N\log\log N/\sqrt{\log N})}$, and output $1$ if it is. Outputs of
the generator are always consistent. A uniform $z$ is consistent with probability at most
$2^N/2^{\lceil\alpha N\rceil}\le2^{-N}$, since for fixed tuples at most $2^N$ strings are images
(\cref{app:average}).
\end{proof}

For $c\ge1/2$ the new algorithms do not contradict $\lenLPRG{c}$, and before 2026 the best known
distinguishers for suitable predicates at linear stretch took time $2^{\Omega(N)}$.

\subsection{Three regimes}\label{sec:regimes}

\begin{restatable}[Three regimes for random local functions]{theorem}{thmregimes}\label{thm:regimes}
Let $k\ge2$ be a constant and $P\colon\{0,1\}^k\to\{0,1\}$. Consider the task family $(\RL_P,\cD_k)$ without
noise.
\begin{enumerate}[label=(\alph*)]
\item\label{it:rbayes} The Bayes risk is at most $N/(m+1)$, and the Bayes predictor runs in time
$\poly(m)\cdot2^{O(N\log\log N/\sqrt{\log N})}$.
\item\label{it:rlin} The learner $\Alin$ is $(\eps,\delta)$-PAC from
$\mVC(D_k(N)+1,\eps,\delta)=O((N^k\log(1/\eps)+\log(1/\delta))/\eps)$ examples and runs in time
$\poly(N,m)$.
\item\label{it:rlower} There is an absolute constant $c_*$ with the following property. For every in-context
learner $A$ and every context length $m$, there is a probabilistic algorithm $A'$ that runs in time
$T_A+c_*(m+1)k\log N$, where $T_A$ is the running time of $A$ on contexts of length $m$, and has advantage
exactly $|1/2-R_m(A)|$ against $G_{P,m+1}$. If $m=m(N)$ is computable in time polynomial in $N$, then $A'$ is a
single algorithm for all $N$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
Parts~\ref{it:rbayes} and~\ref{it:rlin} are \cref{thm:risk,thm:bayesalg,thm:regression} for this $k$-local
class. For~\ref{it:rlower}, $A'$ runs $A$ on the first $m$ outputs and the last tuple and accepts if the
prediction equals the last output. On outputs of the generator it accepts with probability $1-R_m(A)$; on
uniform bits the last bit is independent of the rest, so it accepts with probability $1/2$
(\cref{app:average}).
\end{proof}

\begin{restatable}[The three regimes under the hypotheses]{corollary}{corregimes}\label[corollary]{cor:regimes}
\begin{enumerate}[label=(\alph*)]
\item\label{it:cpoly} Assume $\LPRG_s$, with predicate $P$ of arity $k$. Let $A$ be a polynomial-time in-context
learner for $(\RL_P,\cD_k)$ and $m(N)\le\lceil N^s\rceil-1$ a context length computable in time polynomial in
$N$. Then $R_{m(N)}(A)\ge1/6$ for all sufficiently large $N$. At $m=\lceil N^s\rceil-1$ the Bayes risk is at most
$N^{1-s}$, and $\Alin$ has risk at most $\eps$ from $O(N^k\log(1/\eps)/\eps)$ examples.
\item\label{it:clen} Assume $\lenLPRG{c}$, with predicate $P$ of arity $k$ and constant $\alpha_0$. Let
$\alpha\ge\max\{\alpha_0,7\}$ be a constant and $m(N)=\lceil\alpha N\rceil-1$. Every in-context learner that runs
in time $2^{N/(\log N)^c-1}$ on contexts of length $m(N)$ has $R_{m(N)}(A)\ge1/6$ for all sufficiently large $N$,
while the Bayes predictor has risk at most $1/\alpha<1/6$ and runs in time $2^{O(N\log\log N/\sqrt{\log N})}$.
\end{enumerate}
\end{restatable}

So, at context length $\lceil\alpha N\rceil-1$, the time needed for risk below $1/6$ on random local functions has
exponent between $N/(\log N)^c$ under $\lenLPRG{c}$ and $O(N\log\log N/\sqrt{\log N})$, which is $N/\polylog N$
on both sides when $c$ is a constant at least $1/2$. The Bayes predictor of the refutations is optimal up to
polylogarithmic factors in the exponent. Between $N^s$ and $N^k$ examples the complexity is open; the
thresholds of refutation and recovery for planted constraint satisfaction problems, near $N^{t/2}$ for
predicates uncorrelated with all parities of fewer than $t$ inputs, suggest where polynomial time
begins~\cite{FPV18,KMOW17}.

\section{Consequences for transformers}\label{sec:transformers}

The lower bounds above hold for every algorithm. This section states them for transformers that write a
chain of thought, and it compares the two explanations of in-context learning.

\subsection{Chains of thought}\label{sec:cot}

We model a trained transformer only by its cost. A \emph{sequence model} with $p$ parameters maps a sequence
of $\ell$ tokens to a next token. We assume that this map can be computed in time $(p+\ell)^{c_M}$ for a
constant $c_M$, as it can for a transformer with $p$ parameters of polynomial precision and polynomially many
layers and heads. The model answers a context and a query, encoded with $\poly(N)$ tokens per example, after
generating a \emph{chain of thought} of at most $L$ tokens. Generating $L$ tokens from a prompt of $\ell$
tokens takes time at most $(L+1)(p+\ell+L)^{c_M}\le(p+\ell+L)^{c_M+1}$.

The hypotheses we use are statements about algorithms, so the models must be produced by an algorithm too.
A family $(M_N)$ of sequence models is \emph{uniform} if a fixed deterministic algorithm outputs the parameters
of $M_N$ in time polynomial in $N$, for example a polynomial-time training procedure run with a fixed random
seed. Let $L(N)$ be the
largest length of a chain of thought of $M_N$ on the inputs under consideration.

\begin{restatable}[Chain-of-thought lengths]{corollary}{cortransformers}\label[corollary]{cor:transformers}
Let $(M_N)$ be a uniform family of sequence models with $p(N)\le N^{O(1)}$ parameters, as above.
\begin{enumerate}[label=(\alph*)]
\item\label{it:tseth} Assume \cref{hyp:cnfseth}, and let $\gamma,K,c_\gamma$ be as in
\cref{thm:hardness}\ref{it:seth}. If $M_N$ outputs $\Bayes(S,x)$ for every consistent context of at most
$N^{c_\gamma}$ examples of $\BP_{\lceil K\log N\rceil}$ in dimension $N$ and every query, then
$L(N)>2^{(1-\gamma)N/(c_M+1)}-N^{O(1)}$ for infinitely many $N$. So $L(N)=2^{\Omega(N)}$ for infinitely many $N$.
\item\label{it:tlen} Assume $\lenETH{C}$ and let $\theta>0$. If $M_N$ outputs $\Bayes(S,x)$ for every consistent
context of at most $36N^2$ examples of $\LD_3$ in dimension $N$ and every query, then
$L(N)\ge2^{N/(\log N)^{C+\theta}}$ for infinitely many $N$.
\item\label{it:tprg} Assume $\LPRG_s$ with predicate $P$, and let $m(N)\le\lceil N^s\rceil-1$ be computable in time
polynomial in $N$. If $L(N)\le N^{O(1)}$, then $M$ has risk at least $1/6$ on $(\RL_P,\cD_k)$ at context length
$m(N)$ for all sufficiently large $N$.
\item\label{it:tlenprg} Assume $\lenLPRG{c}$ with predicate $P$, and let $\alpha$ and $m(N)$ be as in
\cref{cor:regimes}\ref{it:clen}. If $L(N)\le2^{N/((c_M+2)(\log N)^{c})}$ for all sufficiently large $N$, then $M$
has risk at least $1/6$ on $(\RL_P,\cD_k)$ at context length $m(N)$ for all sufficiently large $N$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
Computing the parameters and then simulating $M_N$ is an algorithm of time $N^{O(1)}+(p+\ell+L)^{c_M+1}$, and
on the inputs considered the prompt length $\ell$ is polynomial in $N$. In~\ref{it:tseth} and~\ref{it:tlen}, an
algorithm that computes $\Bayes(S,x)$ on all these contexts is excluded below the times of
\cref{thm:hardness}; solving for $L$ gives the bounds. Parts~\ref{it:tprg} and~\ref{it:tlenprg} are
\cref{cor:regimes} for the simulation (\cref{app:average}).
\end{proof}

For families with arbitrary trained weights, parts~\ref{it:tprg} and~\ref{it:tlenprg} hold under the versions of
the generator hypotheses that allow non-uniform distinguishers, such as circuits of the stated size, and
parts~\ref{it:tseth} and~\ref{it:tlen} would need non-uniform versions of CNF-SETH and $\lenETH{C}$.
Conversely, transformers that generate a chain of thought can simulate Turing machines~\cite{PBM21,MS24}, so the
algorithm of
\cref{thm:bayesalg} can in principle run in a chain of thought of subexponential length for locality
$o((\log N)^{1/4}/\sqrt{\log\log N})$. Before the refutation of ETH, the best known algorithms for the Bayes
prediction of $\LD_3$ took time $2^{\Omega(N)}$; under $\lenETH{C}$, a uniform family that computes it needs
chains of thought of length $2^{N/(\log N)^{C+\theta}}$ for infinitely many $N$.

\subsection{Bayesian and algorithmic in-context learning}\label{sec:twoviews}

Two explanations of in-context learning are current. The Bayesian one holds that a model trained on a task
distribution predicts like its posterior~\cite{XRLM22,MHPGH22,PAG24}. The algorithmic one holds that the model
runs a learning algorithm on its context, such as least squares, ridge regression or gradient
descent~\cite{GTLV22,ASA+23,vONR+23,BCW+23}. Raventós, Paul, Chen and Ganguli~\cite{RPCG23} find both in one
setting: trained on few regression tasks, a transformer follows the Bayes estimator of its pretraining
distribution; trained on many, it leaves that estimator and follows ridge regression, which lets it solve new
tasks.

For discrete task families with local structure, our results give the computational side of this picture.
The Bayes estimator over $2^N$ tasks is a counting problem: computing it on all contexts costs time
$2^{N/\polylog N}$ at constant locality and $2^{(1-\gamma)N}$ at logarithmic locality under the surviving
hypotheses (\cref{thm:hardness}), and on random local functions no efficient learner reaches the Bayes risk at
the context lengths where the Bayes estimator does (\cref{cor:regimes}). The algorithmic alternative is
efficient: least squares over local Fourier features learns every $\kappa$-local family from $N^{O(\kappa)}$
examples (\cref{thm:regression}), and for binarized perceptrons and literal disjunctions a linear program
learns from $O(N\log(1/\eps)/\eps)$ examples (\cref{thm:lp}). In-context least squares and ridge regression are
known to be implementable by transformers~\cite{ASA+23,BCW+23}, here with $\Psi(x)$ as the representation of
an input. A polynomial-size model produced by a polynomial-time training procedure can therefore be an
efficient in-context learner for such a family, but, unless the hypotheses fail, not a Bayes estimator for it.

The setting of~\cite{RPCG23} differs from ours: its discrete pretraining distributions are explicit lists of
regression tasks, for which the Bayes estimator is a finite mixture whose cost is linear in the number of
tasks. Our results concern exponentially many tasks with local structure, where the cost of the mixture is
the cost of counting.

\section{Related work}\label{sec:related}

\paragraph{The refutation of ETH and learning.}
OpenAI~\cite{OAI26} and Anthropic~\cite{Cla26} refuted ETH by counting the solutions of $k$-CNFs in time
$2^{n/(\log n)^{1/2-o(1)}}$, by polynomial interpolation and by signed sums of tensor networks. The companion
paper~\cite{Li26} derived the locality principle for proper learning, error-profile algorithms for exact
empirical risk minimization, agnostic and private learning, the transitions in locality, accuracy and
treewidth, and a ledger of the conditional lower bounds of learning theory; we use its statements as black
boxes. Bhattacharjee~\cite{Bha26} runs the algorithm of~\cite{OAI26} over arbitrary commutative
$\Q$-algebras, which gives weighted counting with several linear statistics at once.

\paragraph{In-context learning.}
Garg, Tsipras, Liang and Valiant~\cite{GTLV22} trained transformers to learn simple function classes in
context. Akyürek et al.~\cite{ASA+23}, von Oswald et al.~\cite{vONR+23} and Bai et al.~\cite{BCW+23} showed
that transformers can implement gradient descent, least squares, ridge regression and algorithm selection in
context, with statistical guarantees. Xie, Raghunathan, Liang and Ma~\cite{XRLM22} explained in-context learning
as implicit Bayesian inference, prior-fitted networks~\cite{MHPGH22} are trained to approximate posterior
predictives, and Panwar, Ahuja and Goyal~\cite{PAG24} compared trained transformers with Bayes predictors on
several task families. Raventós, Paul, Chen and Ganguli~\cite{RPCG23} observed the transition from the Bayes
estimator of the pretraining distribution to ridge regression as task diversity grows. Bhattamishra et
al.~\cite{BPBK24} studied in-context learning of discrete function classes. Pérez, Barceló and
Marinkovic~\cite{PBM21} and Merrill and Sabharwal~\cite{MS24} studied the computational power of transformers
with intermediate generation. These works concern what in-context learners compute and how well they
generalize; the present paper concerns the computational cost of Bayes-optimal in-context prediction.

\paragraph{Bayesian learning curves, halving and version spaces.}
The halving algorithm goes back to Barzdin and Freivald and to Littlestone~\cite{BF72,Lit88}. Haussler, Kearns
and Schapire~\cite{HKS94} bounded the learning curves of the Bayes and Gibbs algorithms by information gain and
VC dimension. The log-loss regret of Bayes mixtures is standard~\cite{CBL06}. Sampling by self-reducibility is
due to Jerrum, Valiant and Vazirani~\cite{JVV86}.

\paragraph{Proper and improper learning.}
Pitt and Valiant~\cite{PV88} showed that proper learning can be NP-hard when improper learning is easy, as for
$k$-term DNF and $k$-CNF; \cref{cor:price} is a fine-grained, exponential-time form of this contrast for Bayes
prediction. The $\ell_1$ regression algorithm is that of Kalai, Klivans, Mansour and Servedio~\cite{KKMS08}.
Daniely, Linial and Shalev-Shwartz~\cite{DLSS13} showed that more data speeds up improper learning of
halfspaces over sparse vectors, which complements the sample price of \cref{thm:regression}.

\paragraph{Local pseudorandom generators.}
Goldreich proposed random local functions as one-way functions~\cite{Gol00}; Applebaum's survey~\cite{App16}
covers their use as pseudorandom generators. O'Donnell and Witmer~\cite{OW14} gave evidence for polynomial
stretch, and Kothari, Mori, O'Donnell and Witmer~\cite{KMOW17} and Feldman, Perkins and
Vempala~\cite{FPV18} proved sum-of-squares and statistical-query lower bounds for refuting and solving random
and planted constraint satisfaction problems. Daniely and Vardi~\cite{DV21} derived hardness of improper PAC
learning from local pseudorandom generators. Learning parity with noise is solved by the algorithm of Blum,
Kalai and Wasserman~\cite{BKW03}. The step from prediction to distinguishing is Yao's~\cite{Yao82}.

\section{Open problems}\label{sec:open}

\begin{problem}[Typical contexts for natural families]\label{prob:typical}
The worst-case lower bounds of \cref{thm:hardness} use atypical contexts, and the average-case bounds of
\cref{cor:regimes} use random local functions. Is Bayesian inference in context hard on typical episodes of
binarized perceptrons or literal disjunctions on sparse data, for natural input distributions, at locality
$O(\log N)$?
\end{problem}

\begin{problem}[Approximate Bayesian inference]\label{prob:approx}
Our lower bounds exclude additive error $1/4$ on all contexts. With label noise, the posterior is a Gibbs
measure at inverse temperature $\ln((1-\eta)/\eta)$. Is there a noise rate below which approximating the
posterior predictive becomes easy, for example by Markov chain methods, and does the threshold depend on the
locality?
\end{problem}

\begin{problem}[Between $N^s$ and $N^k$ examples]\label{prob:middle}
For random local functions of arity $k$, polynomial-time learning needs more than $N^s$ examples under
$\LPRG_s$ and succeeds from $O(N^k)$. What is the time needed from $N^{1+\beta}$ examples, as a function of
$\beta$? Spectral refutation trades density for time on random instances; can it be combined with the
algorithms of the refutation of ETH to beat $2^{N/\sqrt{\log N}}$ at superlinear context length?
\end{problem}

\begin{problem}[The locality window]\label{prob:window}
By \cref{thm:bayesequiv}, the complexity of exact Bayesian inference in context at locality between $(\log
N)^{1/4}$ and $K\log N$ is that of $\#k$-SAT for $k=(\log N)^{\Theta(1)}$, the window of~\cite[Open
Problem~1]{Li26}. Is approximate Bayesian inference in context easier there than exact counting?
\end{problem}

\begin{problem}[Bayes risk without Bayes inference]\label{prob:risk}
For binarized perceptrons on $(K\log N)$-sparse data, $\Alp$ has risk $O(N\log m/m)$ and the Bayes risk is at
most $N/(m+1)$. Can a polynomial-time in-context learner achieve risk $R^*_m+\eps$ for every input
distribution and every $\eps>0$, with $m$ polynomial in $N/\eps$, or is the Bayes risk itself hard to reach for
this family?
\end{problem}

\newcommand{\etalchar}[1]{$^{#1}$}

\clearpage
\appendix
\section{Proofs for Sections~\ref{sec:prelim} and~\ref{sec:bayes}}\label{app:bayes}

The proofs are hierarchical in the style of Lamport~\cite{Lam95}: each step is a claim with its own proof,
and \textsc{q.e.d.} marks the step that concludes its level.

\subsection{The Bayes decision rule}

\lembayesrule*

\begin{proof}[Proof of \cref{lem:bayesrule}]
\begin{steps}
\step{1}{1} Condition on the inputs $x_1,\dots,x_{m+1}$ and the labels $y_1,\dots,y_m$. Then the task has
distribution $\pi_S$, and $\Pr[y_{m+1}=1\mid S,x_{m+1}]=\hat p_S(x_{m+1})$.
\pf The inputs are independent of the task and of the noise. Given the inputs, the probability of the labels
$y_1,\dots,y_m$ under task $w$ is $\prod_{i\le m}\eta^{[h_w(x_i)\ne y_i]}(1-\eta)^{[h_w(x_i)=y_i]}
=(1-\eta)^m\mu^{e_S(w)}$, and the prior is uniform, so the posterior is proportional to $\omega_S(w)$. The
target is $h_w(x_{m+1})\oplus\xi_{m+1}$ with $\xi_{m+1}$ independent of everything else, so it is $1$ with
probability $\sum_w\pi_S(w)\,[(1-\eta)h_w(x_{m+1})+\eta(1-h_w(x_{m+1}))]=\hat p_S(x_{m+1})$.

\step{1}{2} For every in-context learner $A$, the conditional error probability given $S$ and $x_{m+1}$ is at least
$\min\{\hat p,1-\hat p\}$, with $\hat p=\hat p_S(x_{m+1})$, and $\Bayes$ attains it.
\pf Given $S$ and $x_{m+1}$, the output of $A$ depends only on its own random bits, which are independent of
the target. If $A$ outputs $1$ with conditional probability $q$, it errs with probability
$q(1-\hat p)+(1-q)\hat p\ge\min\{\hat p,1-\hat p\}$. Since $\hat p-1/2=(1-2\eta)(p_S(x_{m+1})-1/2)$ and
$\eta<1/2$, the predictor $\Bayes$ outputs $1$ exactly when $\hat p\ge1/2$, so its conditional error is
$\min\{\hat p,1-\hat p\}$.

\qedstep{1}{3}
\pf Take expectations in \sref{1}{2}.
\end{steps}
\end{proof}

\subsection{Algorithms}

\thmbayesalg*

\begin{proof}[Proof of \cref{thm:bayesalg}]
\begin{steps}
\step{1}{1} \Let $S^+$ be $S$ followed by the example $(x,1)$. Then
$\omega_{S^+}(w)=\omega_S(w)\,\mu^{[h_w(x)\ne1]}$ for every $w$.
\pf The error count of $w$ on $S^+$ is $e_S(w)+[h_w(x)\ne1]$.

\step{1}{2} Part~\ref{it:noiseless} holds.
\begin{steps}
\step{2}{1} $p_S(x)=|\VS(S^+)|/|\VS(S)|$.
\pf For $\eta=0$ the posterior is uniform on $\VS(S)$, and the descriptions in $\VS(S)$ with $h_w(x)=1$ are
exactly those in $\VS(S^+)$.
\step{2}{2} $p_S(x)$ and $\Bayes(S,x)$ can be computed in time $\poly(N,m)\cdot2^\kappa\cdot T_\kappa(N)$.
\pf \Cref{fact:vs} computes both counts, for samples of sizes $m$ and $m+1$. Both are integers below
$2^{N+1}$, so the quotient and its comparison with $1/2$ take polynomial time.
\step{2}{3} The Gibbs predictor runs exactly in the same time.
\pf \Cref{fact:vs} draws a uniform element $w$ of $\VS(S)$, which is a draw from $\pi_S$, and $h_w(x)$ is
computable in polynomial time.
\step{2}{4} If $\kappa=o((\log N)^{1/4}/\sqrt{\log\log N})$, the time is $\poly(m)\cdot2^{o(N)}$.
\pf Then $\kappa^2g(N)=\kappa^2N\log\log N/\sqrt{\log N}=o(N)$ and $2^\kappa=2^{o(N)}$, and
$\poly(N)=2^{o(N)}$.
\qedstep{2}{5}
\end{steps}

\step{1}{3} Part~\ref{it:noisy} holds.
\begin{steps}
\step{2}{1} \Let, for $j\in\{0,\dots,m\}$, $a_j$ and $b_j$ be the numbers of descriptions $w$ with $e_S(w)=j$ and
$h_w(x)=1$, respectively $h_w(x)=0$, and \Let $b_{-1}=a_{m+1}=0$. \Let $c_j$ and $c^+_j$ be the coefficients
of $V^j$ in $E_S$ and $E_{S^+}$. Then $c_j=a_j+b_j$ for $0\le j\le m$ and $c^+_j=a_j+b_{j-1}$ for $0\le j\le
m+1$.
\pf By \sref{1}{1} with $V$ in place of $\mu$: a description with $h_w(x)=1$ contributes $V^{e_S(w)}$ to
$E_{S^+}$, and one with $h_w(x)=0$ contributes $V^{e_S(w)+1}$.
\step{2}{2} The numbers $a_j,b_j$ for $0\le j\le m$ are determined by the coefficients: $a_j=c^+_j-b_{j-1}$ and
$b_j=c_j-a_j$, in the order $j=0,1,\dots,m$.
\pf By \sref{2}{1} and induction on $j$, starting from $b_{-1}=0$.
\step{2}{3} $p_S(x)=\sum_{j=0}^ma_j\mu^j\big/\sum_{j=0}^mc_j\mu^j$, and the denominator is positive.
\pf $\sum_{w:h_w(x)=1}\omega_S(w)=\sum_ja_j\mu^j$ and $Z_S=\sum_jc_j\mu^j$. Since $\mu>0$ and
$\sum_jc_j=2^N$, $Z_S>0$.
\step{2}{4} $p_S(x)$ and $\Bayes(S,x)$ can be computed in time $\poly(N,m,\log b)\cdot2^{O(s/\sqrt{\log s})}$.
\pf \Cref{fact:profile} computes $E_S$ and $E_{S^+}$; the parameter of the second is $s$, and that of the
first is at most $s$. With $\mu=a/(b-a)$, multiplying numerator and denominator by $(b-a)^m$ turns them into
the integers $\sum_ja_ja^j(b-a)^{m-j}$ and $\sum_jc_ja^j(b-a)^{m-j}$, which have $O(N+m\log b)$ bits, since
$a_j,c_j\le2^N$. Computing them, the quotient and its comparison with $1/2$ takes time $\poly(N,m,\log b)$.
\step{2}{5} The Gibbs predictor runs in time $\poly(N,m,\log b)\cdot2^{O(s/\sqrt{\log s})}$, exactly given exact
samples from explicitly given distributions on $\{0,\dots,m\}$, and otherwise within statistical distance $\nu$.
\pf Apply \cref{fact:expmech} with $\lambda=\ln(1/\mu)>0$. It samples $w$ with probability proportional to
$e^{-\lambda e_S(w)}=\mu^{e_S(w)}=\omega_S(w)$, that is, from $\pi_S$; output $h_w(x)$. The distributions on
$\{0,\dots,m\}$ that it samples from have weights $c_j\mu^j$, or, after scaling by $(b-a)^m$, the integers
$c_ja^j(b-a)^{m-j}$ with $O(N+m\log b)$ bits, and computing them adds a factor $\poly(N,m,\log b)$.
\step{2}{6} If $m\ge\max\{\kappa,2\}$ then $s/\sqrt{\log s}\le8\kappa m/\sqrt{\log m}$.
\pf Here $4\kappa(m+1)\le8\kappa m$, $m+2\le2m\le8\kappa m$ and $\kappa^2\le\kappa m$, so $s\le8\kappa m$, and
$s\ge m$ gives $\log s\ge\log m$.
\qedstep{2}{7}
\end{steps}

\qedstep{1}{4}
\end{steps}
\end{proof}

\corfromcount*

\begin{proof}[Proof of \cref{cor:fromcount}]
\begin{steps}
\step{1}{1} $|\VS(S)|$ and $|\VS(S^+)|$ are the numbers of satisfying assignments of $\kappa$-CNFs $\Gamma_S$
and $\Gamma_{S^+}$ on $N$ variables with at most $(m+1)2^\kappa$ clauses each, computable in time
$\poly(N,m)\cdot2^\kappa$.
\pf \Cref{fact:vscnf} for the samples $S$ and $S^+$.
\qedstep{1}{2}
\pf Count both with the assumed algorithm, in time $T(N,(m+1)2^\kappa)$ each because $T$ is nondecreasing,
and output the quotient, which is $p_S(x)$ by \sref{2}{1} of the proof of \cref{thm:bayesalg}.
\end{steps}
\end{proof}

\subsection{The Bayes risk}

\thmrisk*

\begin{proof}[Proof of \cref{thm:risk}]
\begin{steps}
\step{1}{1} \Let an infinite episode draw $w$ uniformly, inputs $x_1,x_2,\dots$ independently from $\cD$ and
noise bits $\xi_1,\xi_2,\dots$, with $y_t=h_w(x_t)\oplus\xi_t$, and \Let $S_t$ be its first $t$ examples. Let
$(x,y)$ be one more example of the same task, independent of the sequence given $w$. Then
$R^*_t=\Pr[\Bayes(S_t,x_{t+1})\ne y_{t+1}]=\Pr[\Bayes(S_t,x)\ne y]$ for every $t\ge0$.
\pf $(w,S_t,x_{t+1},y_{t+1})$ and $(w,S_t,x,y)$ both have the distribution of an episode of length $t$ with
its task.

\step{1}{2} Part~\ref{it:mono} holds.
\begin{steps}
\step{2}{1} \Let $q_t=\Pr[y=1\mid S_t,x]$. Then $q_t=\hat p_{S_t}(x)$ and $R^*_t=\mathbb E[\min\{q_t,1-q_t\}]$.
\pf By \sref{1}{1} and \cref{lem:bayesrule}.
\step{2}{2} $\mathbb E[q_{t+1}\mid S_t,x]=q_t$.
\pf The tower property, since $(S_t,x)$ is a function of $(S_{t+1},x)$.
\step{2}{3} $\mathbb E[\min\{q_{t+1},1-q_{t+1}\}\mid S_t,x]\le\min\{q_t,1-q_t\}$.
\pf The function $q\mapsto\min\{q,1-q\}$ is concave; apply the conditional Jensen inequality and \sref{2}{2}.
\qedstep{2}{4}
\pf Take expectations in \sref{2}{3} and use \sref{2}{1}.
\end{steps}

\step{1}{3} Without noise, in every infinite episode the predictions $\hat y_t=\Bayes(S_{t-1},x_t)$ are wrong
for at most $N$ indices $t\ge1$.
\begin{steps}
\step{2}{1} $|\VS(S_0)|=2^N$, $\VS(S_t)\subseteq\VS(S_{t-1})$, and $w\in\VS(S_t)$ for all $t$.
\pf Without noise every label is $h_w(x_t)$.
\step{2}{2} If $\hat y_t\ne y_t$, then $|\VS(S_t)|\le|\VS(S_{t-1})|/2$.
\pf Let $p=p_{S_{t-1}}(x_t)$, the fraction of $\VS(S_{t-1})$ that labels $x_t$ positive. If $y_t=1$ and
$\hat y_t=0$, then $p<1/2$ and $|\VS(S_t)|=p\,|\VS(S_{t-1})|$. If $y_t=0$ and $\hat y_t=1$, then $p\ge1/2$ and
$|\VS(S_t)|=(1-p)|\VS(S_{t-1})|$.
\qedstep{2}{3}
\pf After $r$ mistakes, $1\le|\VS(S_t)|\le2^{N-r}$ by \sref{2}{1} and \sref{2}{2}, so $r\le N$.
\end{steps}

\step{1}{4} With noise rate $\eta>0$, $\sum_{t=1}^{m+1}(R^*_{t-1}-\eta)\le(1-2\eta)N/(1-\Hb(\eta))$.
\begin{steps}
\step{2}{1} \Let $P_v(y_{1..T})=\prod_{t\le T}(1-\eta)^{[y_t=h_v(x_t)]}\eta^{[y_t\ne h_v(x_t)]}$ for each
description $v$, given the inputs, and $Q=2^{-N}\sum_vP_v$. Then $Q(y_{1..t})/Q(y_{1..t-1})$ is $\hat p_t$ if
$y_t=1$ and $1-\hat p_t$ if $y_t=0$, where $\hat p_t=\hat p_{S_{t-1}}(x_t)$.
\pf $Q(y_{1..t})/Q(y_{1..t-1})$ is the conditional probability of $y_t$ given the inputs and $y_{1..t-1}$ in
the mixture, which is the predictive probability of \sref{1}{1} of the proof of \cref{lem:bayesrule}.
\step{2}{2} $\sum_{t=1}^{m+1}\log\frac{P_w(y_t\mid x_t)}{Q(y_t\mid S_{t-1},x_t)}\le N$ in every episode, where
$P_w(y_t\mid x_t)$ is the $t$-th factor of $P_w$ and $Q(y_t\mid S_{t-1},x_t)$ is the quotient of \sref{2}{1}.
\pf The sum telescopes to $\log(P_w(y_{1..m+1})/Q(y_{1..m+1}))$, and $Q\ge2^{-N}P_w$.
\step{2}{3} \Let $q_t=(1-\eta)h_w(x_t)+\eta(1-h_w(x_t))$ and
$\KL_t=\KL(\Bern(q_t)\,\|\,\Bern(\hat p_t))$ in bits. Then $\sum_{t=1}^{m+1}\mathbb E[\KL_t]\le N$.
\pf Given $w$, all inputs and $y_{1..t-1}$, the label $y_t$ is $1$ with probability $q_t$, so the conditional
expectation of the $t$-th term of \sref{2}{2} is $\KL_t$. All terms are finite because $\hat p_t\in[\eta,1-\eta]$.
\step{2}{4} If $\hat y_t\ne h_w(x_t)$, then $\KL_t\ge1-\Hb(\eta)$.
\pf For fixed $q$, the divergence $\KL(\Bern(q)\|\Bern(p))$ decreases in $p$ on $(0,q]$ and increases
on $[q,1)$. At $p=1/2$ it equals $1-\Hb(q)$, and $\Hb(q)=\Hb(\eta)$ for $q\in\{\eta,1-\eta\}$. If $h_w(x_t)=1$
and $\hat y_t=0$, then
$q_t=1-\eta>1/2>\hat p_t$. If $h_w(x_t)=0$ and $\hat y_t=1$, then $q_t=\eta<1/2\le\hat p_t$. In both cases
$1/2$ lies between $q_t$ and $\hat p_t$.
\step{2}{5} $\Pr[\hat y_t\ne y_t]=\eta+(1-2\eta)\Pr[\hat y_t\ne h_w(x_t)]$.
\pf Given $w$, $S_{t-1}$ and $x_t$, the noise bit $\xi_t$ is independent and $\hat y_t$ is fixed; the prediction
is wrong with probability $\eta$ if $\hat y_t=h_w(x_t)$ and $1-\eta$ otherwise.
\qedstep{2}{6}
\pf By \sref{1}{1}, $R^*_{t-1}=\Pr[\hat y_t\ne y_t]$. By \sref{2}{5} and \sref{2}{4},
$R^*_{t-1}-\eta\le(1-2\eta)\mathbb E[\KL_t]/(1-\Hb(\eta))$; sum and use \sref{2}{3}.
\end{steps}

\step{1}{5} Part~\ref{it:bound} holds.
\pf Without noise, \sref{1}{3} and \sref{1}{1} give $\sum_{t=1}^{m+1}R^*_{t-1}\le N$, which is the case $\eta=0$
of the inequality of \sref{1}{4}. In both cases, part~\ref{it:mono} gives $R^*_m\le R^*_{t-1}$ for $t\le m+1$,
so $(m+1)(R^*_m-\eta)\le(1-2\eta)N/(1-\Hb(\eta))$.

\step{1}{6} Part~\ref{it:gibbs} holds.
\pf Without noise, let $p=p_S(x)$ for the context $S$ and query $x$ of an episode. Given $S$ and $x$, the task
and the description drawn by $\Gibbs$ are independent draws from $\pi_S$, so $\Gibbs$ errs with probability
$2p(1-p)\le2\min\{p,1-p\}$, and $\Bayes$ errs with probability $\min\{p,1-p\}$ by \cref{lem:bayesrule}. Take
expectations and use part~\ref{it:bound}.

\qedstep{1}{7}
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:hardness}}\label{app:hardness}

\subsection{The gadgets}

\lembayesgadget*

\begin{proof}[Proof of \cref{lem:bayesgadget}]
\begin{steps}
\step{1}{1} $\Gamma_F$ is a $(k+1)$-CNF with $M+n+1$ clauses, none of them tautological.
\pf A clause $\neg a\vee C$ has width $|C|+1\le k+1$ and is tautological only if $C$ is, because $a$ does not
occur in $C$. The clauses $a\vee\neg z_i$ and $a\vee\neg u$ have width $2\le k+1$ and are not tautological. The
$M+n+1$ clauses are distinct.
\step{1}{2} The satisfying assignments with $a=1$ are the assignments $(z,1,u)$ with $z$ satisfying $F$ and
$u\in\{0,1\}$; there are $2\#F$ of them.
\pf With $a=1$ the clauses $a\vee\neg z_i$ and $a\vee\neg u$ hold and $\neg a\vee C$ is equivalent to $C$.
\step{1}{3} Exactly one satisfying assignment has $a=0$, namely $z=0^n$, $u=0$.
\pf With $a=0$ the clauses $\neg a\vee C$ hold, $a\vee\neg z_i$ forces $z_i=0$, and $a\vee\neg u$ forces $u=0$.
\qedstep{1}{4}
\end{steps}
\end{proof}

\lembayescontexts*

\begin{proof}[Proof of \cref{lem:bayescontexts}]
\begin{steps}
\step{1}{1} Part~(a) holds, with a bijection between $\VS(S^{\LD}_F)$ and the satisfying assignments of
$\Gamma_F$ that preserves the value of $a$.
\pf Index the $n+2$ coordinates by $z_1,\dots,z_n,a,u$. For each clause $D$ of $\Gamma_F$, let $x_D$ have entry
$+1$ at the variables that occur positively in $D$, $-1$ at those that occur negatively, and $0$ elsewhere;
it is well defined because $D$ is not tautological, and $|\supp(x_D)|=|D|\le k+1$. By \cref{ex:local}(a),
$h_\sigma(x_D)=1$ if and only if the assignment with value $(1+\sigma_i)/2$ at coordinate $i$ satisfies $D$.
So $\sigma\mapsto((1+\sigma_i)/2)_i$ maps $\VS(S^{\LD}_F)$ bijectively onto the satisfying assignments of
$\Gamma_F$, and the coordinate of $a$ is $+1$ exactly when $a=1$.
\step{1}{2} Part~(b) holds, with a bijection between $\VS(S^{\BP}_F)$ and the satisfying assignments of
$\Gamma_F$ that preserves the value of $a$.
\pf $\Gamma_F$ is a $(k+1)$-CNF without tautological clauses on $n+2$ variables (\cref{lem:bayesgadget}).
\Cref{fact:gadget} with $k+1\ge3$ in place of $k$ gives $p=k-1$ padding coordinates, $M+n+1+(k-1)=M+n+k$
examples in dimension $n+2+k-1=n+k+1$, all labeled $1$, with supports of size at most $2(k+1)-2=2k$. A sign
vector is consistent if and only if its padding coordinates are $1$ and the assignment $\ind[\sigma_i=1]$ of the
first $n+2$ coordinates satisfies $\Gamma_F$; this is a bijection, and it reads $a$ off the coordinate of $a$.
\step{1}{3} In both contexts, $h(e_a)=1$ exactly for the descriptions whose assignment has $a=1$.
\pf For literal disjunctions, $\supp(e_a)=\{a\}$, so $h_\sigma(e_a)=1$ if and only if $\sigma_a=1$. For binarized
perceptrons, $\langle\sigma,e_a\rangle=\sigma_a\ge0$ if and only if $\sigma_a=1$.
\step{1}{4} $p_S(e_a)=2\#F/(2\#F+1)$ in both contexts, and both are consistent.
\pf Without noise the posterior is uniform on the version space, which by \sref{1}{1} and \sref{1}{2} is in
bijection with the $2\#F+1\ge1$ satisfying assignments of $\Gamma_F$, of which $2\#F$ have $a=1$
(\cref{lem:bayesgadget}). Apply \sref{1}{3}.
\qedstep{1}{5}
\pf If $\#F=0$ the predictive is $0$, and if $\#F\ge1$ it is $2\#F/(2\#F+1)\ge2/3$. Solving
$p=2\#F/(2\#F+1)$ gives $\#F=p/(2(1-p))$. The constructions take polynomial time.
\end{steps}
\end{proof}

\lemlengthgadget*

\begin{proof}[Proof of \cref{lem:lengthgadget}]
\begin{steps}
\step{1}{1} One can compute in polynomial time a $3$-CNF $F'$ without tautological clauses, with $n\le2L$
variables and $M\le L$ clauses, that is satisfiable if and only if $F$ is.
\pf Delete the tautological clauses of $F$ and the variables that no longer occur; this changes neither
satisfiability nor the bounds. Replace each clause $\ell_1\vee\dots\vee\ell_r$ with $r\ge4$ by the $r-2$ clauses
$\ell_1\vee\ell_2\vee t_1$, $\neg t_1\vee\ell_3\vee t_2$, \dots, $\neg t_{r-3}\vee\ell_{r-1}\vee\ell_r$ with $r-3$
fresh variables. An assignment that satisfies the clause extends to one that satisfies the chain: set
$t_j=1$ for the indices $j$ before the clause of the chain that contains the first true literal, and $t_j=0$
after it. If every $\ell_i$ is false, the chain forces $t_1=1$, then $t_2=1$, and so on, and its last clause
fails. The occurring variables number at most $L$, the fresh ones at most $\sum_C\max\{0,|C|-3\}\le L$, and the
clauses at most $\sum_C\max\{1,|C|-2\}\le L$. No new clause is tautological.
\step{1}{2} \Let $\Gamma'$ be the CNF on the variables $z$ of $F'$, one fresh variable $y_C$ for each clause $C$
of $F'$ of width $3$, and two more variables $a,u$, with the clauses: $\neg a\vee C$ for each clause $C$ of $F'$
of width at most $2$; $\neg a\vee\ell_1\vee y_C$, $\neg y_C\vee\ell_2\vee\ell_3$ and $a\vee\neg y_C$ for each
clause $C=\ell_1\vee\ell_2\vee\ell_3$; $a\vee\neg z$ for each variable $z$ of $F'$; and $a\vee\neg u$. Then
$\Gamma'$ is a $3$-CNF without tautological clauses on $N\le n+M+2\le3L+2$ variables with at most
$\min\{5L+1,36N^2\}$ clauses.
\pf The fresh variables are distinct, and $F'$ has no tautological clause. Let $F_0$ be $F$ without its
tautological clauses, $L_0\le L$ its length, and $n_0\le N$ the number of its variables. The bounds of
\sref{1}{1} hold with $L_0$ in place of $L$, so $\Gamma'$ has at most $3M+n+1\le5L_0+1$ clauses. The clauses of $F_0$
of width at most $2$ are distinct and not tautological, so there are at most $2n_0+4\binom{n_0}2\le2N^2$ of them,
of total length at most $4N^2$. A clause of $F_0$ of width $r\ge3$ gives $\Gamma'$ at least $r/3$ variables of its
own: one variable $y_C$ if $r=3$, and $r-3$ chain variables and $r-2$ variables $y_C$ if $r\ge4$. So these clauses
have total length at most $3N$. Hence $L_0\le4N^2+3N\le7N^2$ and $5L_0+1\le36N^2$.
\step{1}{3} Exactly one satisfying assignment of $\Gamma'$ has $a=0$.
\pf With $a=0$ the clauses $a\vee\neg z$, $a\vee\neg y_C$ and $a\vee\neg u$ force all other variables to $0$.
The all-zero assignment of them satisfies $\neg a\vee\dots$ through $\neg a$ and $\neg y_C\vee\ell_2\vee\ell_3$
through $\neg y_C$.
\step{1}{4} The number $A$ of satisfying assignments of $\Gamma'$ with $a=1$ is $0$ if $F'$ is unsatisfiable and at
least $2$ otherwise.
\pf With $a=1$, the clauses with the literal $a$ hold, $\neg a\vee C$ reduces to $C$, and the two clauses of a
clause $C$ of width $3$ reduce to $(\ell_1\vee y_C)\wedge(\neg y_C\vee\ell_2\vee\ell_3)$. For a fixed $z$, this
has a solution $y_C$ if and only if $z$ satisfies $C$: if $\ell_1$ is true, $y_C=0$ works; if $\ell_1$ is false,
$y_C$ must be $1$, which works if and only if $\ell_2\vee\ell_3$ holds. So the assignments with $a=1$ exist only
for $z$ satisfying $F'$, each such $z$ has at least one choice of every $y_C$, and $u$ is free.
\step{1}{5} The positive examples of $\LD_3$ for the clauses of $\Gamma'$ form a consistent context in dimension
$N$ with at most $\min\{5L+1,36N^2\}$ examples, and the query $e_a$ has posterior predictive $A/(A+1)$, which is
$0$ if $F$ is unsatisfiable and at least $2/3$ otherwise.
\pf As in \sref{1}{1} and \sref{1}{3}--\sref{1}{4} of the proof of \cref{lem:bayescontexts}, the version space
is in bijection with the satisfying assignments of $\Gamma'$, and $e_a$ is labeled by $a$. Apply \sref{1}{3},
\sref{1}{4} and \sref{1}{1}.
\qedstep{1}{6}
\pf For $\BP_4$, apply \cref{fact:gadget} to $\Gamma'$ with $k=3$: one padding coordinate and one more example,
supports of size at most $4$, and the same bijection, as in \sref{1}{2} of the proof of
\cref{lem:bayescontexts}. All steps take polynomial time.
\end{steps}
\end{proof}

\subsection{Lower bounds}

\thmhardness*

\begin{proof}[Proof of \cref{thm:hardness}]
\begin{steps}
\step{1}{1} If an algorithm $\mathcal A$ outputs a number within $1/4$ of $p_S(e_a)$, with error probability at
most $1/3$, on a context $S$ of \cref{lem:bayescontexts} or \cref{lem:lengthgadget}, then one run of $\mathcal A$
decides the satisfiability of $F$ with error probability at most $1/3$. The same holds for an algorithm that
computes $\Bayes(S,e_a)$, and for $O(1)$ runs of the Gibbs predictor, exact or within statistical distance
$1/6$.
\pf The predictive is $0$ if $F$ is unsatisfiable and at least $2/3$ otherwise, so a number within $1/4$ of it is
at most $1/4$ in the first case and at least $5/12$ in the second; answer ``satisfiable'' when it exceeds $1/3$.
$\Bayes(S,e_a)=1$ exactly when the predictive is at least $1/2$, that is, when $F$ is satisfiable. A run of the
Gibbs predictor outputs $1$ with probability at most $1/6$ in the first case and at least $1/2$ in the second;
twelve runs and the answer ``satisfiable'' when at least four of them output $1$ err with probability less
than $1/7$ in the first case and at most $299/4096<1/13$ in the second.

\step{1}{2} Part~\ref{it:seth} holds under \cref{hyp:cnfseth}.
\begin{steps}
\step{2}{1} \Let $K',c'$ be given by \cref{fact:logsat} for $\gamma/2$, and \Let $K=2K'$ and $c_\gamma=c'+1$.
\Assume an algorithm $\mathcal A$ that does what part~\ref{it:seth} excludes, in time $O(2^{(1-\gamma)N})$.
\step{2}{2} Given a $k$-CNF $F$ on $n$ variables with $k\le K'\log n$ and at most $n^{c'}$ clauses, with $n$ large,
\Let $k_0=\max\{2,\lfloor K'\log n\rfloor\}$, delete the tautological clauses of $F$, and build $S^{\BP}_F$ by
\cref{lem:bayescontexts} with $k_0$ in place of $k$. Then $S^{\BP}_F$ is a consistent context of at most
$N^{c_\gamma}$ positive examples of $\BP_{\lceil K\log N\rceil}$ in dimension $N=n+k_0+1$.
\pf $F$ is a $k_0$-CNF. The supports have size at most $2k_0\le2K'\log n\le K\log N$, and the context has at most
$n^{c'}+n+k_0\le N^{c'+1}$ examples for large $n$.
\step{2}{3} Running $\mathcal A$ on $(S^{\BP}_F,e_a)$ decides $F$ in time $O(2^{(1-\gamma/2)n})$ with error
probability at most $1/3$.
\pf By \sref{1}{1}. The time is $\poly(n)+O(2^{(1-\gamma)(n+K'\log n+1)})=O(2^{(1-\gamma)n}n^{K'})$, which is
$O(2^{(1-\gamma/2)n})$.
\step{2}{4} The same argument applies to $\LD_{\lceil K\log N\rceil}$ with $S^{\LD}_F$, of dimension $n+2$ and
supports of size at most $k_0+1\le K\log N$, and to $\Bayes$ and the Gibbs predictor by \sref{1}{1}.
\qedstep{2}{5}
\pf \sref{2}{3} contradicts \cref{fact:logsat}.
\end{steps}

\step{1}{3} Part~\ref{it:seth} holds under \cref{hyp:cnfeth}.
\pf \Cref{fact:logsat} gives $K',c',\rho'$ for time $O(2^{\rho'n})$. With $K=2K'$, $c_\gamma=c'+1$ and $\rho=\rho'/2$,
the construction of \sref{1}{2} turns an algorithm in time $O(2^{\rho N})$ into one in time
$O(2^{\rho n}n^{K'})=O(2^{\rho'n})$.

\step{1}{4} Part~\ref{it:len} holds.
\begin{steps}
\step{2}{1} \Assume an algorithm $\mathcal A$ that, for all sufficiently large $N$, does what
part~\ref{it:len} excludes in time $2^{f(N)}$, where $f(N)=N/(\log N)^{C+\theta}$.
\step{2}{2} Given a CNF $F$ of length $L$, build the context of \cref{lem:lengthgadget}, of dimension
$N_F\le3L+2$, and run $\mathcal A$. This decides the satisfiability of $F$ with error probability at most $1/3$.
\pf By \sref{1}{1}.
\step{2}{3} The time is at most $2^{L/(\log L)^C}$ for all sufficiently large $L$.
\pf The context has dimension $N_F\le3L+2$ and at most $36N_F^2$ examples, so it is an input of the kind that
$\mathcal A$ handles. Below any fixed dimension there are only finitely many such contexts, because their size is
bounded, so on them $\mathcal A$ takes time $O(1)$. The function $f$ is nondecreasing for $N\ge e^{C+\theta}$. For
large $L$, $f(3L+2)\le4L/(\log L)^{C+\theta}\le L/(2(\log L)^C)$ once $(\log L)^\theta\ge8$, so the time is
$\poly(L)+O(1)+2^{L/(2(\log L)^C)}\le2^{L/(\log L)^C}$.
\step{2}{4} The same holds for $\BP_4$ in dimension $N_F+1$, and for $\Bayes$ and the Gibbs predictor.
\pf By \cref{lem:lengthgadget} and \sref{1}{1}. The $\BP_4$ context has dimension $N_F+1$ and at most
$36N_F^2+1\le36(N_F+1)^2$ examples, and the extra dimension changes $f(3L+2)$ to $f(3L+3)$.
\qedstep{2}{5}
\pf \sref{2}{2}--\sref{2}{4} contradict $\lenETH{C}$.
\end{steps}

\qedstep{1}{5}
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:efficient}}\label{app:efficient}

\subsection{Halfspaces in context}

\prophalfspace*

\begin{proof}[Proof of \cref{prop:halfspace}]
\begin{steps}
\step{1}{1} The statements for $\BP$ hold.
\pf $h^{\BP}_\sigma(x)=\ind[\langle\sigma,x\rangle\ge0]$ is the definition, and $\langle\sigma,x\rangle$ is an
integer, so it is at most $-1$ when it is negative.
\step{1}{2} \Let $t$ be the number of $i\in\supp(x)$ with $x_i=\sigma_i$. Then $\langle\sigma,x\rangle=2t-r$.
\pf Each $i\in\supp(x)$ contributes $\sigma_ix_i=+1$ if $x_i=\sigma_i$ and $-1$ otherwise.
\qedstep{1}{3}
\pf By definition $h^{\LD}_\sigma(x)=\ind[t\ge1]$. By \sref{1}{2}, $t\ge1$ if and only if
$\langle\sigma,x\rangle+r-2=2t-2\ge0$, and $t=0$ gives $-2$.
\end{steps}
\end{proof}

\thmlp*

\begin{proof}[Proof of \cref{thm:lp}]
\begin{steps}
\step{1}{1} If the context is consistent with $\sigma$, then $v=\sigma$ satisfies \eqref{eq:lp}.
\pf By \cref{prop:halfspace}: a positive example has $\langle\sigma,x_i\rangle+c(x_i)\ge0$, and a negative one has
$\langle\sigma,x_i\rangle\le-1$ with $c=0$ for $\BP$, and $\langle\sigma,x_i\rangle+c(x_i)=-2$ for $\LD$.
\step{1}{2} Every solution $v$ of \eqref{eq:lp} classifies every example of the context correctly.
\pf Positive examples get value at least $0$ and negative ones at most $-1<0$.
\step{1}{3} \Let $\mathcal G=\{x\mapsto\ind[\langle v,x\rangle+c(x)\ge0]:v\in\R^n\}$. It contains every
$h_\sigma$ and has VC dimension at most $n+1$.
\pf It contains $h_\sigma$ by \cref{prop:halfspace}. Every element is $x\mapsto\ind[\langle(v,1),(x,c(x))\rangle\ge0]$,
the restriction of a homogeneous halfspace in $\R^{n+1}$ to the image of $x\mapsto(x,c(x))$, and homogeneous
halfspaces in $\R^{n+1}$ have VC dimension $n+1$.
\step{1}{4} $\Alp$ runs in time $\poly(n,m)$.
\pf \eqref{eq:lp} is a linear program with $n$ variables and $m$ constraints whose coefficients are in
$\{-1,0,1\}$ and whose right-hand sides are integers of absolute value at most $n+2$. Linear programming in
polynomial time decides feasibility and finds a rational solution.
\step{1}{5} $\Alp$ is $(\eps,\delta)$-PAC from $\mVC(n+1,\eps,\delta)$ examples.
\pf In the realizable case, \sref{1}{1} and \sref{1}{2} show that the output is an element of $\mathcal G$
consistent with the context. Apply \cref{fact:samples}(a) with \sref{1}{3}.
\qedstep{1}{6}
\pf For the risk, let $\eps_m=C_B(n+2)\log(2m)/m$ and $\delta_m=1/m$. If $\eps_m\ge1$ there is nothing to prove.
Otherwise $\eps_m\ge1/m$, so $\log(2/\eps_m)\le\log(2m)$ and $\mVC(n+1,\eps_m,\delta_m)\le C_B(n+2)\log(2m)/\eps_m=m$.
By \sref{1}{5} the risk is at most $\eps_m+\delta_m=O(n\log m/m)$.
\end{steps}
\end{proof}

\subsection{Local Fourier features and regression}

\thmlinear*

\begin{proof}[Proof of \cref{thm:linear}]
\begin{steps}
\step{1}{1} For every $x$ and every $\beta\in\{0,1\}^{R(x)}$,
$f_x(\beta)=\sum_{T\subseteq R(x)}\psi_T(x)\chi_T(\beta)$.
\pf This is the Fourier expansion of a function on $\{0,1\}^{R(x)}$~\cite[Chapter~1]{ODo14}: the characters
$\chi_T$, $T\subseteq R(x)$, are orthonormal for the uniform measure, and $\psi_T(x)$ is the coefficient of
$\chi_T$.
\step{1}{2} $h_w(x)=\langle\Phi(w),\Psi(x)\rangle$.
\pf For $T\subseteq R(x)$ we have $\chi_T(w|_{R(x)})=\chi_T(w)$. So by \sref{1}{1}, $h_w(x)=f_x(w|_{R(x)})$ equals
$\sum_{T\subseteq R(x)}\psi_T(x)\chi_T(w)$. Every $T\subseteq R(x)$ has $|T|\le\kappa$, and
$\psi_T(x)=0$ for the other $T$ with $|T|\le\kappa$.
\step{1}{3} $\Psi(x)$ has at most $2^{|R(x)|}$ nonzero entries, all in $2^{-\kappa}\Z$, and it can be computed in
time $\poly(N,|x|)\cdot\kappa2^\kappa$.
\pf Only $T\subseteq R(x)$ give nonzero entries. Each entry is $2^{-|R(x)|}$ times an integer. Compute $R(x)$, the
$2^{|R(x)|}$ values of $f_x$, each in time $\poly(N,|x|)$, and the Walsh--Hadamard transform of the value table
in $O(|R(x)|2^{|R(x)|})$ operations.
\qedstep{1}{4}
\pf For $1\le\kappa\le N$ and $j\le\kappa$ we have $(\kappa/N)^\kappa\le(\kappa/N)^j$, so
$(\kappa/N)^\kappa\sum_{j\le\kappa}\binom Nj\le\sum_{j\le N}\binom Nj(\kappa/N)^j=(1+\kappa/N)^N\le e^\kappa$.
\end{steps}
\end{proof}

\thmregression*

\begin{proof}[Proof of \cref{thm:regression}]
\begin{steps}
\step{1}{1} \Let $\mathcal G_\Psi=\{x\mapsto\ind[\langle v,\Psi(x)\rangle\ge\theta]:v\in\R^{D_\kappa},\theta\in\R\}$.
It has VC dimension at most $D_\kappa+1$, and it contains every $h_w$.
\pf Its elements are affine halfspaces in $\R^{D_\kappa}$ composed with $\Psi$. By \cref{thm:linear},
$h_w(x)=\langle\Phi(w),\Psi(x)\rangle\in\{0,1\}$, so $h_w(x)=\ind[\langle\Phi(w),\Psi(x)\rangle\ge1/2]$.

\step{1}{2} Part~\ref{it:alin} holds.
\pf In the realizable case $v=\Phi(w)$ solves the system, so Gaussian elimination over $\Q$ finds a solution
$v$. Every solution has $\langle v,\Psi(x_i)\rangle=y_i\in\{0,1\}$, so the output
$\ind[\langle v,\Psi(\cdot)\rangle\ge1/2]\in\mathcal G_\Psi$ is consistent with the context. Apply
\cref{fact:samples}(a) with \sref{1}{1}.

\step{1}{3} Part~\ref{it:aone} holds.
\begin{steps}
\step{2}{1} \Let $\cD'$ be a distribution on $\cX\times\{0,1\}$, let $w^*$ minimize the error of $h_w$ under
$\cD'$, and let $\hat v$ be the regression solution. Then
$\sum_i|\langle\hat v,\Psi(x_i)\rangle-y_i|\le\sum_i[h_{w^*}(x_i)\ne y_i]$.
\pf $\Phi(w^*)$ is a feasible point with $|\langle\Phi(w^*),\Psi(x_i)\rangle-y_i|=[h_{w^*}(x_i)\ne y_i]$, by
\cref{thm:linear}.
\step{2}{2} Let $z\in\R$, $y\in\{0,1\}$ and $\bar z=\min\{\max\{z,0\},1\}$. If $\theta$ is uniform in $[0,1]$,
then $\Pr_\theta[\ind[z\ge\theta]\ne y]=|\bar z-y|\le|z-y|$.
\pf If $y=1$, the error event is $\theta>z$; if $y=0$, it is $\theta\le z$.
\step{2}{3} The classifier $g$ chosen by $\Aone$ makes at most as many errors on the context as $h_{w^*}$.
\pf By \sref{2}{2} and \sref{2}{1}, the average over $\theta\in[0,1]$ of the number of errors of
$\ind[\langle\hat v,\Psi(\cdot)\rangle\ge\theta]$ is at most the number of errors of $h_{w^*}$, so some $\theta$
achieves at most that number. The number of errors is a step function of $\theta$ that changes only at the
values $\langle\hat v,\Psi(x_i)\rangle$, and on each piece its value is attained at the right end of the piece,
at $0$ or at $1$; so the minimum over $[0,1]$ is attained at one of at most $m+2$ candidates, which $\Aone$ tries.
\step{2}{4} With probability at least $1-\delta$, $g$ has error at most $\opt+\eps$ under $\cD'$.
\pf By \cref{fact:samples}(b) and \sref{1}{1}, with probability at least $1-\delta$ every element of
$\mathcal G_\Psi$, in particular $g$ and $h_{w^*}$, has empirical error within $\eps/2$ of its error. Then the
error of $g$ is at most its empirical error plus $\eps/2$, which by \sref{2}{3} is at most the empirical error of
$h_{w^*}$ plus $\eps/2$, which is at most $\opt+\eps$.
\qedstep{2}{5}
\pf For an episode with noise rate $\eta$ and a fixed task $w$, the examples are independent draws from the
distribution of $(x,h_w(x)\oplus\xi)$, under which $h_w$ has error $\eta$, so $\opt\le\eta$, and the query with its
target is one more draw. By \sref{2}{4} the risk is at most $\eta+\eps+\delta$.
\end{steps}

\step{1}{4} Part~(c) holds.
\pf Computing $\Psi(x_1),\dots,\Psi(x_m)$ takes time $m\cdot\poly(N)\cdot\kappa2^\kappa$ by \cref{thm:linear}.
Gaussian elimination over $\Q$ and linear programming with $D_\kappa+m$ variables and $O(m)$ constraints, with
entries in $2^{-\kappa}\Z$ of polynomial size, take time $\poly(D_\kappa,m)$, and the threshold search takes
time $\poly(m,D_\kappa)$. Since $D_\kappa\le(eN/\kappa)^\kappa=2^{\kappa\log(eN/\kappa)}$, this is polynomial for
constant $\kappa$, $N^{O(\log N)}$ for $\kappa=O(\log N)$, and $2^{o(N)}\poly(m)$ when $\kappa\log(eN/\kappa)=o(N)$,
since then also $2^\kappa=2^{o(N)}$.

\qedstep{1}{5}
\end{steps}
\end{proof}

\section{Proofs for Sections~\ref{sec:average} and~\ref{sec:transformers}}\label{app:average}

\proplprgfalse*

\begin{proof}[Proof of \cref{prop:lprgfalse}]
\begin{steps}
\step{1}{1} \Let $m=\lceil\alpha N\rceil\ge2N$, and \Let the algorithm $A$, on input $(\tau,z)$, form the context
$S=((\tau_j,z_j))_{j\le m}$ of $\RL_P$, compute $|\VS(S)|$, and output $1$ if and only if $|\VS(S)|>0$. Then $A$ is
deterministic and runs in time $\poly(N)\cdot2^{O(N\log\log N/\sqrt{\log N})}$.
\pf $\RL_P$ is $k$-local, so \cref{fact:vs} takes time $\poly(N,m)\cdot2^k\cdot2^{C_1k^2g(N)}$, with $k$ and $\alpha$
constant.
\step{1}{2} On outputs of the generator, $A$ outputs $1$ with probability $1$.
\pf The task $w$ lies in $\VS(S)$.
\step{1}{3} On uniform $z$, $A$ outputs $1$ with probability at most $2^{-N}$.
\pf For fixed $\tau$, $\VS(S)\ne\emptyset$ means that $z$ is one of the at most $2^N$ strings $G_{P,m}(\tau;w')$,
and $z$ is uniform among $2^m\ge2^{2N}$ strings.
\qedstep{1}{4}
\pf The advantage of $A$ is at least $1-2^{-N}>1/3$ at every $N$. For $c<1/2$, the exponent
$N\log\log N/\sqrt{\log N}$ is $o(N/(\log N)^c)$, so the time of $A$ is at most $2^{N/(\log N)^c}$ for large $N$.
So $G_{P,\lceil\alpha N\rceil}$ is not $2^{N/(\log N)^c}$-pseudorandom, for any $k$, $P$ and $\alpha\ge2$, and no
choice of $\alpha_0$ in $\lenLPRG{c}$ works.
\end{steps}
\end{proof}

\thmregimes*

\begin{proof}[Proof of \cref{thm:regimes}]
\begin{steps}
\step{1}{1} Part~\ref{it:rbayes} holds.
\pf \Cref{thm:risk}\ref{it:bound} without noise, and \cref{thm:bayesalg}\ref{it:noiseless} with $\kappa=k$
constant, where $\poly(N,m)\cdot2^k\cdot T_k(N)=\poly(m)\cdot2^{O(N\log\log N/\sqrt{\log N})}$.
\step{1}{2} Part~\ref{it:rlin} holds.
\pf \Cref{thm:regression}\ref{it:alin} with $\kappa=k$, where $D_k(N)\le(eN/k)^k=O(N^k)$, so
$\mVC(D_k(N)+1,\eps,\delta)=O((N^k\log(1/\eps)+\log(1/\delta))/\eps)$ and the time is $\poly(N,m)$.
\step{1}{3} Part~\ref{it:rlower} holds.
\begin{steps}
\step{2}{1} \Let $A'$, on input $(\tau_1,\dots,\tau_{m+1},z_1,\dots,z_{m+1})$, run $A$ on the context
$((\tau_j,z_j))_{j\le m}$ and the query $\tau_{m+1}$, and output $1$ if and only if the prediction equals
$z_{m+1}$. Then $A'$ runs in time $T_A+c_*(m+1)k\log N$ for an absolute constant $c_*$, and if $m(N)$ is computable
in time polynomial in $N$, $A'$ is one algorithm for all $N$.
\pf Besides running $A$, $A'$ copies its input, which has $O((m+1)k\log N)$ bits, and compares two bits. The
number $m$ is read off the length of the input.
\step{2}{2} On outputs of the generator, $A'$ outputs $1$ with probability $1-R_m(A)$.
\pf For uniform $w$ and independent uniform tuples, $(\tau,G_{P,m+1}(\tau;w))$ is a noiseless episode of length
$m$ of the task family $(\RL_P,\cD_k)$, with target $z_{m+1}$.
\step{2}{3} On uniform $z$, $A'$ outputs $1$ with probability $1/2$.
\pf $z_{m+1}$ is uniform and independent of the context, of the query and of the random bits of $A$.
\qedstep{2}{4}
\pf The advantage of $A'$ is $|1-R_m(A)-1/2|=|1/2-R_m(A)|$ by \sref{2}{2} and \sref{2}{3}.
\end{steps}
\qedstep{1}{4}
\end{steps}
\end{proof}

\corregimes*

\begin{proof}[Proof of \cref{cor:regimes}]
\begin{steps}
\step{1}{1} Part~\ref{it:cpoly} holds.
\begin{steps}
\step{2}{1} \Let $A''$, on an input with $\lceil N^s\rceil$ outputs, compute $m(N)$ and run the algorithm $A'$ of
\cref{thm:regimes}\ref{it:rlower} on the first $m(N)+1$ outputs and their tuples. Then $A''$ is one algorithm,
it runs in time polynomial in $N$, and its advantage against $G_{P,\lceil N^s\rceil}$ is $|1/2-R_{m(N)}(A)|$.
\pf $A$ runs in time polynomial in its input, whose length is polynomial in $N$ because
$m(N)\le N^s$, and $m(N)$ is computable in polynomial time. The first $m(N)+1$ outputs of
$G_{P,\lceil N^s\rceil}$ with their tuples are distributed as $G_{P,m(N)+1}$, and those of a uniform string are
uniform, so the advantage is that of $A'$.
\step{2}{2} $R_{m(N)}(A)\ge1/6$ for all sufficiently large $N$.
\pf By $\LPRG_s$ the advantage of $A''$ is at most $1/3$ for all large $N$, so $|1/2-R_{m(N)}(A)|\le1/3$.
\qedstep{2}{3}
\pf At $m=\lceil N^s\rceil-1$, \cref{thm:regimes}\ref{it:rbayes} gives $R^*_m\le N/\lceil N^s\rceil\le N^{1-s}$, and
\cref{thm:regimes}\ref{it:rlin} with $\delta=\eps/2$ and $\eps/2$ in place of $\eps$ gives the claim for $\Alin$.
\end{steps}
\step{1}{2} Part~\ref{it:clen} holds.
\pf Here $m(N)+1=\lceil\alpha N\rceil$ is computable in polynomial time. The algorithm $A'$ of
\cref{thm:regimes}\ref{it:rlower} for $A$ runs in time $2^{N/(\log N)^c-1}+c_*\lceil\alpha N\rceil k\log N\le2^{N/(\log
N)^c}$ for large $N$, so by $\lenLPRG{c}$ with this $\alpha\ge\alpha_0$ its advantage
$|1/2-R_{m(N)}(A)|$ is at most $1/3$ for all large $N$, and $R_{m(N)}(A)\ge1/6$. The Bayes risk is at most
$N/(m(N)+1)=N/\lceil\alpha N\rceil\le1/\alpha\le1/7$, and the time of the Bayes predictor is that of
\cref{thm:regimes}\ref{it:rbayes} with $m=O(N)$.
\qedstep{1}{3}
\end{steps}
\end{proof}

\cortransformers*

\begin{proof}[Proof of \cref{cor:transformers}]
\begin{steps}
\step{1}{1} \Let $\mathcal S$ be the algorithm that, given an input of dimension $N$, computes the parameters of
$M_N$ and generates its chain of thought and answer. On a prompt of length $\ell$ it runs in time at most
$N^{O(1)}+(p+\ell+L(N))^{c_M+1}$, and on the inputs of each part $\ell\le N^{O(1)}$.
\pf The family is uniform, each of the at most $L(N)+1$ generated tokens takes time at most
$(p+\ell+L(N))^{c_M}$, and in every part the contexts have polynomially many examples: at most $N^{c_\gamma}$ in
\ref{it:tseth}, at most $36N^2$ in~\ref{it:tlen}, and $m(N)\le N^s$ in~\ref{it:tprg} and~\ref{it:tlenprg}.
\step{1}{2} Part~\ref{it:tseth} holds.
\pf Suppose that $L(N)\le2^{(1-\gamma)N/(c_M+1)}-p(N)-\ell_{\max}(N)$ for all large $N$, where $\ell_{\max}(N)\le
N^{O(1)}$ is the largest prompt length. Then $\mathcal S$ computes $\Bayes(S,x)$ on all the contexts of
\cref{thm:hardness}\ref{it:seth} in time $N^{O(1)}+2^{(1-\gamma)N}=O(2^{(1-\gamma)N})$, which that theorem excludes.
\step{1}{3} Part~\ref{it:tlen} holds.
\pf Suppose that $L(N)<2^{N/(\log N)^{C+\theta}}$ for all large $N$. Then the time of $\mathcal S$ is at most
$N^{O(1)}+(N^{O(1)}+2^{N/(\log N)^{C+\theta}})^{c_M+1}\le2^{(c_M+2)N/(\log N)^{C+\theta}}\le2^{N/(\log N)^{C+\theta/2}}$
for large $N$, which \cref{thm:hardness}\ref{it:len} with $\theta/2$ in place of $\theta$ excludes.
\step{1}{4} Part~\ref{it:tprg} holds.
\pf With $L(N)\le N^{O(1)}$, $\mathcal S$ is a polynomial-time in-context learner; apply
\cref{cor:regimes}\ref{it:cpoly}.
\qedstep{1}{5}
\pf For part~\ref{it:tlenprg}, if $L(N)\le2^{N/((c_M+2)(\log N)^c)}$ for all large $N$, the time of $\mathcal S$ on
contexts of length $m(N)=O(N)$ is at most $N^{O(1)}+(N^{O(1)}+2^{N/((c_M+2)(\log N)^c)})^{c_M+1}$, which is at most
$2^{N/(\log N)^c-1}$ for large $N$. Apply \cref{cor:regimes}\ref{it:clen}.
\end{steps}
\end{proof}


\begin{thebibliography}{vONR{\etalchar{+}}23}

\bibitem[App16]{App16}
Benny Applebaum.
\newblock Cryptographic hardness of random local functions: {S}urvey.
\newblock {\em Computational Complexity}, 25(3):667--722, 2016.

\bibitem[ASA{\etalchar{+}}23]{ASA+23}
Ekin Aky{\"u}rek, Dale Schuurmans, Jacob Andreas, Tengyu Ma, and Denny Zhou.
\newblock What learning algorithm is in-context learning? {I}nvestigations with
  linear models.
\newblock In {\em 11th International Conference on Learning Representations
  (ICLR)}, 2023.

\bibitem[BCW{\etalchar{+}}23]{BCW+23}
Yu~Bai, Fan Chen, Huan Wang, Caiming Xiong, and Song Mei.
\newblock Transformers as statisticians: {P}rovable in-context learning with
  in-context algorithm selection.
\newblock In {\em Advances in Neural Information Processing Systems 36
  (NeurIPS)}, 2023.

\bibitem[BEHW89]{BEHW89}
Anselm Blumer, Andrzej Ehrenfeucht, David Haussler, and Manfred~K. Warmuth.
\newblock Learnability and the {V}apnik--{C}hervonenkis dimension.
\newblock {\em Journal of the ACM}, 36(4):929--965, 1989.

\bibitem[BF72]{BF72}
J.~M. Barzdin and R.~V. Freivald.
\newblock On the prediction of general recursive functions.
\newblock {\em Doklady Akademii Nauk SSSR}, 206(3):521--524, 1972.
\newblock English translation in Soviet Mathematics Doklady 13:1224--1228.

\bibitem[Bha26]{Bha26}
Deep Bhattacharjee.
\newblock Subexponential weighted counting and exact optimisation.
\newblock Hexagon preprint hexagon:2610.00594v1, dated October 29, 2026.
  \url{https://hexagonmath.org/2610.00594v1}, 2026.

\bibitem[BKW03]{BKW03}
Avrim Blum, Adam Kalai, and Hal Wasserman.
\newblock Noise-tolerant learning, the parity problem, and the statistical
  query model.
\newblock {\em Journal of the ACM}, 50(4):506--519, 2003.

\bibitem[BPBK24]{BPBK24}
Satwik Bhattamishra, Arkil Patel, Phil Blunsom, and Varun Kanade.
\newblock Understanding in-context learning in transformers and {LLM}s by
  learning to learn discrete functions.
\newblock In {\em 12th International Conference on Learning Representations
  (ICLR)}, 2024.

\bibitem[CBL06]{CBL06}
Nicol{\`o} Cesa-Bianchi and G{\'a}bor Lugosi.
\newblock {\em Prediction, Learning, and Games}.
\newblock Cambridge University Press, 2006.

\bibitem[CIP06]{CIP06}
Chris Calabro, Russell Impagliazzo, and Ramamohan Paturi.
\newblock A duality between clause width and clause density for {SAT}.
\newblock In {\em 21st Annual IEEE Conference on Computational Complexity
  (CCC)}, pages 252--260, 2006.

\bibitem[{Cla}26]{Cla26}
{Claude (Anthropic)}.
\newblock A $2^{o(n)}$ time algorithm for 3-{SAT}.
\newblock Hexagon preprint hexagon:2610.00577v1, dated October 26, 2026.
  \url{https://hexagonmath.org/2610.00577v1}. Lean development at
  \url{https://github.com/anthropics/formal-math/tree/main/eth}, 2026.

\bibitem[CRTY23]{CRTY23}
Lijie Chen, Ron~D. Rothblum, Roei Tell, and Eylon Yogev.
\newblock On exponential-time hypotheses, derandomization, and circuit lower
  bounds.
\newblock {\em Journal of the ACM}, 70(4):1--62, 2023.

\bibitem[DLSS13]{DLSS13}
Amit Daniely, Nati Linial, and Shai Shalev-Shwartz.
\newblock More data speeds up training time in learning halfspaces over sparse
  vectors.
\newblock In {\em Advances in Neural Information Processing Systems 26 (NIPS)},
  2013.

\bibitem[DV21]{DV21}
Amit Daniely and Gal Vardi.
\newblock From local pseudorandom generators to hardness of learning.
\newblock In {\em 34th Conference on Learning Theory (COLT)}, volume 134 of
  {\em PMLR}, pages 1358--1394, 2021.

\bibitem[FPV18]{FPV18}
Vitaly Feldman, Will Perkins, and Santosh Vempala.
\newblock On the complexity of random satisfiability problems with planted
  solutions.
\newblock {\em SIAM Journal on Computing}, 47(4):1294--1338, 2018.

\bibitem[Gol00]{Gol00}
Oded Goldreich.
\newblock Candidate one-way functions based on expander graphs.
\newblock Technical Report TR00-090, Electronic Colloquium on Computational
  Complexity, 2000.

\bibitem[GTLV22]{GTLV22}
Shivam Garg, Dimitris Tsipras, Percy Liang, and Gregory Valiant.
\newblock What can transformers learn in-context? {A} case study of simple
  function classes.
\newblock In {\em Advances in Neural Information Processing Systems 35
  (NeurIPS)}, 2022.

\bibitem[HKS94]{HKS94}
David Haussler, Michael Kearns, and Robert~E. Schapire.
\newblock Bounds on the sample complexity of {B}ayesian learning using
  information theory and the {VC} dimension.
\newblock {\em Machine Learning}, 14(1):83--113, 1994.

\bibitem[JVV86]{JVV86}
Mark~R. Jerrum, Leslie~G. Valiant, and Vijay~V. Vazirani.
\newblock Random generation of combinatorial structures from a uniform
  distribution.
\newblock {\em Theoretical Computer Science}, 43:169--188, 1986.

\bibitem[KKMS08]{KKMS08}
Adam~Tauman Kalai, Adam~R. Klivans, Yishay Mansour, and Rocco~A. Servedio.
\newblock Agnostically learning halfspaces.
\newblock {\em SIAM Journal on Computing}, 37(6):1777--1805, 2008.

\bibitem[KMOW17]{KMOW17}
Pravesh~K. Kothari, Ryuhei Mori, Ryan O'Donnell, and David Witmer.
\newblock Sum of squares lower bounds for refuting any {CSP}.
\newblock In {\em 49th Annual ACM Symposium on Theory of Computing (STOC)},
  pages 132--145, 2017.

\bibitem[Lam95]{Lam95}
Leslie Lamport.
\newblock How to write a proof.
\newblock {\em The American Mathematical Monthly}, 102(7):600--608, 1995.

\bibitem[Li26]{Li26}
Xiaoyu Li.
\newblock What does the refutation of the {E}xponential {T}ime {H}ypothesis
  mean for learning theory?
\newblock Hexagon preprint hexagon:2610.00613v2.
  \url{https://hexagonmath.org/2610.00613v2}, 2026.

\bibitem[Lit88]{Lit88}
Nick Littlestone.
\newblock Learning quickly when irrelevant attributes abound: A new
  linear-threshold algorithm.
\newblock {\em Machine Learning}, 2(4):285--318, 1988.

\bibitem[MHA{\etalchar{+}}22]{MHPGH22}
Samuel M{\"u}ller, Noah Hollmann, Sebastian~Pineda Arango, Josif Grabocka, and
  Frank Hutter.
\newblock Transformers can do {B}ayesian inference.
\newblock In {\em 10th International Conference on Learning Representations
  (ICLR)}, 2022.

\bibitem[MS24]{MS24}
William Merrill and Ashish Sabharwal.
\newblock The expressive power of transformers with chain of thought.
\newblock In {\em 12th International Conference on Learning Representations
  (ICLR)}, 2024.

\bibitem[O'D14]{ODo14}
Ryan O'Donnell.
\newblock {\em Analysis of {B}oolean Functions}.
\newblock Cambridge University Press, 2014.

\bibitem[{Ope}26]{OAI26}
{OpenAI}.
\newblock The {E}xponential {T}ime {H}ypothesis is false.
\newblock OpenAI Math Release preprint, dated October 17, 2026, revised October
  25, 2026, released October 26, 2026.
  \url{https://github.com/openai/math/blob/main/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026/paper.pdf},
  2026.

\bibitem[OW14]{OW14}
Ryan O'Donnell and David Witmer.
\newblock Goldreich's {PRG}: {E}vidence for near-optimal polynomial stretch.
\newblock In {\em 29th IEEE Conference on Computational Complexity (CCC)},
  pages 1--12, 2014.

\bibitem[PAG24]{PAG24}
Madhur Panwar, Kabir Ahuja, and Navin Goyal.
\newblock In-context learning through the {B}ayesian prism.
\newblock In {\em 12th International Conference on Learning Representations
  (ICLR)}, 2024.

\bibitem[PBM21]{PBM21}
Jorge P{\'e}rez, Pablo Barcel{\'o}, and Javier Marinkovic.
\newblock Attention is {T}uring-complete.
\newblock {\em Journal of Machine Learning Research}, 22(75):1--35, 2021.

\bibitem[PV88]{PV88}
Leonard Pitt and Leslie~G. Valiant.
\newblock Computational limitations on learning from examples.
\newblock {\em Journal of the ACM}, 35(4):965--984, 1988.

\bibitem[RPCG23]{RPCG23}
Allan Ravent{\'o}s, Mansheej Paul, Feng Chen, and Surya Ganguli.
\newblock Pretraining task diversity and the emergence of non-{B}ayesian
  in-context learning for regression.
\newblock In {\em Advances in Neural Information Processing Systems 36
  (NeurIPS)}, 2023.

\bibitem[Sch05]{Sch05}
Rainer Schuler.
\newblock An algorithm for the satisfiability problem of formulas in
  conjunctive normal form.
\newblock {\em Journal of Algorithms}, 54(1):40--44, 2005.

\bibitem[SSBD14]{SSBD14}
Shai Shalev-Shwartz and Shai Ben-David.
\newblock {\em Understanding Machine Learning: From Theory to Algorithms}.
\newblock Cambridge University Press, 2014.

\bibitem[vONR{\etalchar{+}}23]{vONR+23}
Johannes von Oswald, Eyvind Niklasson, Ettore Randazzo, Jo{\~a}o Sacramento,
  Alexander Mordvintsev, Andrey Zhmoginov, and Max Vladymyrov.
\newblock Transformers learn in-context by gradient descent.
\newblock In {\em 40th International Conference on Machine Learning (ICML)},
  volume 202 of {\em PMLR}, pages 35151--35174, 2023.

\bibitem[XRLM22]{XRLM22}
Sang~Michael Xie, Aditi Raghunathan, Percy Liang, and Tengyu Ma.
\newblock An explanation of in-context learning as implicit {B}ayesian
  inference.
\newblock In {\em 10th International Conference on Learning Representations
  (ICLR)}, 2022.

\bibitem[Yao82]{Yao82}
Andrew~C. Yao.
\newblock Theory and applications of trapdoor functions.
\newblock In {\em 23rd Annual Symposium on Foundations of Computer Science
  (FOCS)}, pages 80--91, 1982.

\end{thebibliography}
\end{document}